\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}

\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{%
  pdfstartpage={},
  pdftitle={Reconstructing a projective plane from its noncollinear triples},
  pdfauthor={Yeongjun Kim},
  pdfkeywords={projective planes, 3-uniform hypergraphs, link graphs,
    positive codegree, hypergraph Turan problems, linear spaces, embedding}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\title{Reconstructing a projective plane\\from its noncollinear
triples\thanks{An earlier version of the main results of this paper appeared as
a section of the author's research report \cite{report}, see
Section~\ref{subsec:earlier}.}}
\author{Yeongjun Kim\\{\small Department of Mathematics Education, Seoul National University}\\{\small \href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $q\ge2$ and $0\le b<q$ be integers, and let $H$ be a nonempty $3$-uniform
hypergraph on $q^2+q+1-b$ points with minimum positive codegree at least
$q^2-b$, that is, every pair of points that lies in an edge lies in at least
$q^2-b$ edges. The noncollinear triples that remain when $b$ points are
deleted from a projective plane of order $q$ have this property. We prove that
the points of $H$ can be identified with points of a projective plane of order
$q$ in such a way that all edges are noncollinear if and only if every vertex
link of $H$ is $(q+1)$-partite, and that $H$ then determines the plane and all
its lines. If $2b\le q$, it is enough to assume that no link contains
$K_{q+2}$. Under this assumption the minimum positive codegree is at most
$q^2-b$, and for $2b\le q$ equality is therefore possible if and only if there
is a projective plane of order $q$. The upper bound follows from work of Luo,
and for $b=0$ the characterization of equality is due to Teschke. A hypergraph
with $11$ points and $130$ edges shows that the weaker assumption is not
enough when $q=3$ and $b=2$. We also determine which sets of noncollinear
triples can be absent.
\end{abstract}

\noindent\textbf{Keywords.} Projective planes, $3$-uniform hypergraphs,
link graphs, positive codegree, hypergraph Tur\'an problems, linear spaces,
embedding.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.}
05C65 (primary), 05B25, 05C35, 51E15 (secondary).

\section{A plane without its lines}\label{sec:intro}

Take a projective plane of order $q$, forget its lines, and keep only the
set of triples of points that are not collinear. Nothing is lost, since the
line through $x$ and $y$ consists of $x$, $y$ and all points $z$ for which
$xyz$ is not in the set. (In the language of matroids, the noncollinear triples
are the bases of the rank-three matroid of the plane.) Now let a few points
disappear together with all triples containing them, and let some of the
remaining triples be dropped as well. A triple that we do not see may be
collinear, or it may have been dropped. Can the plane still be recovered? And
how can we tell whether a given set of triples comes from a plane at all?

Throughout, $q\ge2$ and $0\le b<q$ are integers, and
\begin{equation}\label{eq:orders}
 Q=q+1,\qquad N=q^2+q+1 .
\end{equation}
A \emph{$3$-graph}, or $3$-uniform hypergraph, $H$ on a set $V$ is a set of
three-element subsets of $V$, called its edges, and $xyz$ stands for
$\{x,y,z\}$. The \emph{link} of
a point $x$ is the graph $G_x$ on $V\setminus\{x\}$ in which $yz$ is an
edge when $xyz\in H$. We write $d_H(xy)$ for the number of edges of $H$
that contain $x$ and $y$, and $\delta_2^+(H)$ for the smallest positive
value of $d_H$, the \emph{minimum positive codegree} of $H$.

Let $|V|=N-b$, and suppose that the edges of $H$ are noncollinear triples of
a projective plane of order $q$ from which $b$ points have been deleted. The
lines through $x$ divide the other points into $Q$ sets, and two points of
the same set are not adjacent in $G_x$. Hence $G_x$ is $Q$-partite. If no
noncollinear triple has been dropped, then $d_H(xy)\ge(N-b)-Q=q^2-b$ for
all $x$ and $y$, because a line has at most $Q$ points in $V$. We keep two
consequences of this, and neither of them mentions a line.
\begin{equation}\tag{H}\label{eq:H}
 K_{Q+1}\not\subseteq G_x\ \text{ for every }x\in V,\qquad\qquad
 \delta_2^+(H)\ge q^2-b .
\end{equation}

For every nonempty $3$-graph $H$ on $N-b$ points in which no link contains
$K_{Q+1}$, the number $\delta_2^+(H)$ is at most $q^2-b$. So \eqref{eq:H}
describes the $3$-graphs with equality in a bound of Tur\'an type for positive
codegrees. The bound follows from work of Luo
\cite[Corollary~1 and Theorem~3]{luo}, which gives
$\delta_2^+(H)\le q^2|V|/N$ for every nonempty $3$-graph $H$ on a finite set
$V$ whose links contain no $K_{Q+1}$. For $|V|=N-b$ the right-hand side is
$q^2-b+bQ/N$, and $bQ/N<1$. (Lemma~\ref{lem:pairs} contains a short direct
proof.) For $b=0$ the $3$-graphs with equality are known.
Teschke \cite[Corollary~1]{teschke} showed that equality in Luo's bound holds
only for the balanced blow-ups of the $3$-graph of noncollinear triples of a
plane of order $q$. In a \emph{balanced blow-up} every point is replaced by the
same number of copies, and every edge by all triples that consist of one copy of
each of its points. On $N$ points there is only one copy of each point, so
\eqref{eq:H} with $b=0$ means that $H$ is the set of all noncollinear triples of
a plane. As soon as points are missing,
\begin{equation}\label{eq:below}
 \frac{q^2-b}{N-b}<\frac{q^2}{N},
\end{equation}
and an analysis of equality in Luo's bound no longer applies. The conclusion
itself can fail. For $q=3$ and $b=2$ there is a $3$-graph with $11$ points
and $130$ edges that satisfies \eqref{eq:H}, although its points cannot be
placed in a projective plane of order $3$ in such a way that all edges are
noncollinear (Example~\ref{ex:eleven}).

In that example the links at nine of the eleven points are not $4$-partite.
Our first theorem says that nothing else can go wrong. What takes the place
of equality in its proof is a count of those lines of the hidden plane that
have not lost a point. They can be recognized in $H$, and they determine all
other lines. An \emph{embedding} of $H$ in a projective plane $\Pi$ is an
injective map from $V$ to the points of $\Pi$ that sends every edge of $H$ to
a noncollinear triple. Three points of $V$ with noncollinear images need not
form an edge.

\begin{theorem}[Link criterion]\label{thm:criterion}
Let $q\ge2$ and $0\le b<q$ be integers, and let $H$ be a nonempty $3$-graph
on a set $V$ of $q^2+q+1-b$ points with $\delta_2^+(H)\ge q^2-b$. Then $H$
embeds in a projective plane of order $q$ if and only if every link of $H$ is
$(q+1)$-partite. In this case the partition of each link into $q+1$
independent sets is unique, and the embedding is unique up to an isomorphism
of planes that fixes the points of $V$. The line through two points
$x,y\in V$ meets $V$ in the set
\begin{equation}\label{eq:trace}
 L_{xy}=\bigl\{z\in C_{xy}:\ D\cap C_{xy}=\{z\}\text{ for some }
   D\in\mathcal D\bigr\},
\end{equation}
where $C_{xy}=\{x,y\}\cup\{z\in V: xyz\notin H\}$ and $\mathcal D$ is the
family of all sets $D\subseteq V$ of $q+1$ points with $C_{uv}=D$ for all
distinct $u,v\in D$.
\end{theorem}

The criterion asks for a partition at each point separately. That the
partitions at different points fit together is part of the conclusion. If all
links are $Q$-partite, they contain no $K_{Q+1}$, so \eqref{eq:H} is
satisfied whenever one of the two equivalent conditions holds. The
set $C_{xy}$ contains the points of $V$ on the line through $x$ and $y$, and
it also contains every point $z$ for which the noncollinear triple $xyz$ has
been dropped. The formula removes these points with the help of $\mathcal D$,
which turns out to be the family of lines that have lost no point. We call
them \emph{full lines}.

The full lines are also the key to the proof. Partition the link of a point
$x$ into $Q$ independent sets. By \eqref{eq:H} each of them has at most $q$
points, and together they have only $b<q$ points less than $Q$ sets of size
$q$. So at least $Q-b\ge2$ of them have exactly $q$ points. Such a set,
together with $x$, looks like a full line from $x$, but there could be an
edge of $H$ inside it that is seen from its other points. A weighted count
over all such sets excludes this (Lemma~\ref{lem:full}). Hence every point
lies on at least $Q-b$ full lines, and the full lines decide the rest. For
two points $x$ and $y$ let $A$ be the line through them as it is seen from
$x$, and $A'$ the same line as it is seen from $y$. Suppose that $A\ne A'$
for some pair. Choose the pair such that the larger of the two sets, say
$A$, is as large as possible, and put $d=Q-|A|$. It turns out that every
point $z\in A\setminus A'$ lies on more than $d$ full lines. These lines meet
$A'$ in distinct points outside $A$. But $A$ and $A'$ are both contained in
$C_{xy}$, which has at most $Q$ points, so that only $d$ such points are
available.

Theorem~\ref{thm:criterion} leads to a test. Let $H$ be a nonempty $3$-graph
on $N-b$ points with $\delta_2^+(H)\ge q^2-b$. Compute the sets in
\eqref{eq:trace}, and check whether they are the lines of a linear space, which
means that each of them has at least two points and that any two points lie on
exactly one of them. Check also whether there are exactly $Q$ of these lines
through each point, and whether none of them contains an edge of $H$. This
takes polynomial time, it involves no search for partitions of the links, and
it succeeds exactly when $H$ has an embedding (Section~\ref{subsec:test}).

\subsection{When the partitions come for free}

If at most $q/2$ points are missing, the partitions need not be assumed. It
is enough that the links contain no $K_{Q+1}$.

\begin{theorem}[Automatic reconstruction]\label{thm:auto}
Let $q\ge2$ and $b\ge0$ be integers with $2b\le q$, and let $H$ be a nonempty
$3$-graph on $q^2+q+1-b$ points such that no link of $H$ contains $K_{q+2}$
and $\delta_2^+(H)\ge q^2-b$. Then $H$ embeds in a projective plane of order
$q$, and the embedding is unique up to an isomorphism of planes that fixes
the points of $H$. Consequently, the maximum of $\delta_2^+(H)$ over all
nonempty $3$-graphs $H$ on $q^2+q+1-b$ points in which no link contains
$K_{q+2}$ is equal to $q^2-b$ if and only if there is a projective plane of
order $q$.
\end{theorem}

For $b=0$ this follows from Teschke's classification
\cite[Corollary~1]{teschke}. The proof below treats all $b\le q/2$ together
and does not use it.

A $3$-graph that satisfies \eqref{eq:H} with $2b\le q$ is therefore as hard
to find as a plane. There is no projective plane of order $6$ \cite{br}, so
for $0\le b\le3$ every nonempty $3$-graph on $43-b$ points without $K_8$ in
a link has a pair of points that lies in at least one and at most $35-b$
edges. Since there is no plane of order $10$ \cite{lts}, the same is true
for $0\le b\le5$ with $111-b$ points, $K_{12}$ and $99-b$ edges.

The number $q/2$ has a simple origin. The link of a point has $q^2+q-b$
vertices, and each of them is adjacent to all but at most $q-1$ of the
others. If $2b<q$, then by a theorem of Goddard and Lyle \cite{gl} the link
consists of $q-1$ independent sets and a triangle-free graph. We show that
this is also true for $2b=q$ (Lemma~\ref{lem:decomp}), and then have to prove
that the triangle-free graph is bipartite. For most parameters this follows
by counting full lines once more. The last case is $q=6$ and $b=3$, where the
triangle-free graph could arise from a five-cycle by replacing every vertex by
two independent vertices. There the ten edges of a complete graph on five points
would have to be partitioned into triangles, and three does not divide ten.

Theorem~\ref{thm:auto} does not extend to all $b<q$, as the example with
eleven points shows. Section~\ref{sec:questions} discusses the range
$q/2<b<q$. The bound $b<q$ in Theorem~\ref{thm:criterion} cannot be replaced
by $b\le q$. If a copy of one point is added to the $3$-graph of noncollinear
triples of an affine plane of order $q$, one obtains a $3$-graph on
$q^2+1=N-q$ points that has $Q$-partite links and minimum positive codegree
$q^2-q$, but it does not embed in a projective plane of order $q$
(Example~\ref{ex:clone}).

\subsection{Which triples can be dropped}

It remains to describe the $3$-graphs in Theorem~\ref{thm:criterion} that
have an embedding. They are obtained from a plane by deleting $b$ points and
dropping some noncollinear triples, and the following theorem says which
triples can be dropped.

\begin{theorem}[Triples that can be dropped]\label{thm:omit}
Let $\Pi$ be a projective plane of order $q\ge2$, let $B$ be a set of $b<q$
points of $\Pi$, and let $V$ be the set of the other points. Let
$\mathcal E$ be a set of noncollinear triples in $V$, and let $H$ consist of
all other noncollinear triples in $V$. Then $H$ is nonempty and satisfies
$\delta_2^+(H)\ge q^2-b$ if and only if, for all distinct $x,y\in V$,
\[
 d_{\mathcal E}(xy)\ \le\
 \text{the number of points of $B$ on the line through $x$ and $y$},
\]
where $d_{\mathcal E}(xy)$ is the number of triples in $\mathcal E$ that
contain $x$ and $y$. In this case, with $Q$ and $N$ as in \eqref{eq:orders},
\begin{equation}\label{eq:count}
 |H|=\binom{N-b}3-N\binom Q3+bQ\binom q2-(q-1)\binom b2+t(B)-|\mathcal E|,
\end{equation}
where $t(B)$ is the number of collinear triples in $B$. If $b\le2$, then
$\mathcal E=\emptyset$. For fixed $q$ and $b\ge3$, the number $|H|$ is largest
exactly when $B$ is collinear and $\mathcal E$ is empty.
\end{theorem}

If $xyz$ is dropped, each side of the triangle $xyz$ must contain a deleted
point. These three points are distinct, and this is why nothing can be dropped
if $b\le2$. For $b\ge3$ triples can really be absent
(Section~\ref{subsec:omit}). By Theorem~\ref{thm:auto}, every $3$-graph that
satisfies \eqref{eq:H} with $2b\le q$ arises from a plane as in
Theorem~\ref{thm:omit}.

\subsection{Earlier work}\label{subsec:earlier}

Tur\'an problems for the minimum positive codegree were introduced by
Halfpap, Lemons and Palmer \cite{hlp}. The links of a $3$-graph contain no
$K_{Q+1}$ exactly when the $3$-graph does not contain the \emph{suspension} of
$K_{Q+1}$, also called a \emph{generalized daisy}, which consists of all triples
formed by one fixed point and two of $Q+1$ other points. For $q=2$, Balogh,
Halfpap, Lidick\'y and Palmer \cite{bhlp} determined the largest possible value
of $\delta_2^+$ asymptotically, and balanced blow-ups of the complement of the
Fano plane attain it. Luo \cite{luo} proved the upper bound $q^2|V|/N$ for all
$q$. The balanced blow-ups of the $3$-graph of noncollinear triples of a plane
show that it is asymptotically sharp for prime powers $q$, see
\cite[Theorem~1.4]{hhlzz}. Teschke \cite{teschke} proved that
the resulting density is attained only if there is a plane of order $q$,
described all $3$-graphs with equality on any number of points, and obtained
stability results on $N$ or more points. In the present paper the number of
points is at most $N$, and for $b\ge1$ the ratio in \eqref{eq:below} is below
Luo's density.

F\"uredi asked for the largest asymptotic edge density of $3$-graphs whose
links are all $t$-partite, see \cite{hhlzz}. If $q=t-1$ is a prime power, a
recursive construction of Goldwasser \cite[Theorem~1.1]{hhlzz} gives the
density $q^2/(N+1)$. It starts from the $3$-graph of noncollinear triples of a
plane of order $q$. Teschke \cite[Theorem~A]{teschke} proved that this density
is optimal for $t\ge32$. These results concern the number of edges when the
number of points is large. In Theorem~\ref{thm:criterion} the links satisfy
the same condition with $t=Q$, but the number of points is at most $N$, the
positive codegrees are bounded from below, and the plane itself is recovered
from the $3$-graph.

Once the lines are known, $H$ gives a finite linear space on $N-b$ points
with $Q$ lines through each point. That such a space embeds in a projective
plane of order $q$ is a theorem of Vanstone and de Witte, see
\cite[Theorem~1.2]{stinson}. Sun \cite[Lemma~A.1]{sun} proved the case
$q>b^2$ by adding one point at a time, using lines that lack a single point.
We give a short argument of this kind for all $b<q$ in Lemma~\ref{lem:fill}. It
yields existence and uniqueness together and keeps the paper self-contained, but
neither statement is new. The space has $q^2+q+1$ lines, as the proof of that
lemma shows. So in dual form its points are the lines of a \emph{partial
projective plane} of order $q$. Such a partial plane consists of lines with
$q+1$ points each in a set of $q^2+q+1$ points, and any two of its lines have
exactly one common point. Dow \cite[p.~200]{dow} derives, by adding one line at
a time, that every partial projective plane of order $q$ with at least $q^2$
lines can be extended to a projective plane of order $q$ on the same points. By
\cite[Theorem~B]{dow} there is at most one such plane if the number of lines is
larger than $q^2-q+1$.

The decomposition of dense $K_{Q+1}$-free graphs that we use for
Theorem~\ref{thm:auto} is due to Goddard and Lyle \cite{gl}. We need its boundary
case, which we prove in Lemma~\ref{lem:decomp}. Lemma~\ref{lem:odd} on
triangle-free graphs, including the case of equality, is due to Andr\'asfai,
Erd\H os and S\'os \cite{aes}.

Earlier versions of the three theorems of this paper are contained in
Section~22 of the author's research report \cite{report}.
Theorem~\ref{thm:criterion}, with the test that follows from it, corresponds to
Theorem~22.5 there, Theorem~\ref{thm:auto} to the case $2b\le q$ of
Theorem~22.16, and Theorem~\ref{thm:omit} to Corollary~22.17. The two examples
in Section~\ref{sec:examples} are Examples~22.7 and~22.8 of the report. The
statements have not been strengthened here. The proofs use the same ideas, but
they have been reorganized and are written out in more detail. The $3$-graphs
constructed in Section~\ref{sec:questions} and the questions asked there are not
in the report. (The join of two five-cycles in that section is the complement of
one of the seven graphs in Lemma~22.6 of the report.) Theorem~22.16 of the report
also states the conclusion of Theorem~\ref{thm:auto} for the single pair
$(q,b)=(12,7)$, with an additional argument for this pair. This case is not
included here, and neither are the further results of Section~22 for $q=12$ and
on prescribed parallel classes.

\subsection{Organization}

Section~\ref{sec:links} describes what a single link says about the lines
through a point. Section~\ref{sec:criterion} proves
Theorems~\ref{thm:criterion} and \ref{thm:omit}. The proof of
Theorem~\ref{thm:auto} occupies Sections~\ref{sec:dense}, \ref{sec:agree}
and \ref{sec:remainder}. They treat, in this order, the structure of a link,
the consistency of full lines without the assumption on partitions, and the
triangle-free remainder. Section~\ref{sec:examples} contains the two
examples, and Section~\ref{sec:questions} discusses open questions. The
proofs of the three theorems are self-contained.

\section{Links and pair degrees}\label{sec:links}

For distinct points $x,y$ of a $3$-graph $H$ on $V$ put
\[
 C_{xy}=\{x,y\}\cup\{z\in V: xyz\notin H\},\qquad\text{so that}\qquad
 |C_{xy}|=|V|-d_H(xy).
\]
In the link $G_x$ the set $C_{xy}\setminus\{x\}$ consists of $y$ and its
non-neighbours. We call it the \emph{closed non-neighbourhood} of $y$ in
$G_x$.

\begin{lemma}[Largest positive codegree]\label{lem:pairs}
Let $q\ge2$ and $0\le b<q$ be integers, and let $H$ be a nonempty $3$-graph
on a set $V$ of $q^2+q+1-b$ points whose links contain no $K_{q+2}$. Then
$\delta_2^+(H)\le q^2-b$. If equality holds, then every pair of points lies
in an edge, and for all distinct $x,y\in V$ there are at most $q-1$ points
$z\in V\setminus\{x,y\}$ with $xyz\notin H$.
\end{lemma}
\begin{proof}
Let $x$ be a point on an edge, let $U$ be the set of non-isolated vertices
of $G_x$, and put $m=|U|$ and $\delta=\delta_2^+(H)$. Every vertex of $U$
has at least $\delta$ neighbours, all of them in $U$, so its closed
non-neighbourhood contains at most $m-\delta$ vertices of $U$. Let $K$ be a
largest clique of $G_x$. Since $x$ lies on an edge, $K$ has at least two
vertices, and so $K\subseteq U$. It has at most $Q$ vertices, and since it
cannot be enlarged, every vertex of $U$ lies in the closed non-neighbourhood
of some vertex of $K$. Hence $m\le Q(m-\delta)$, that is, $\delta\le qm/Q$.
Since $m\le N-b-1=qQ-b$, this gives
\[
 \delta\le q^2-\frac{bq}{Q}=q^2-b+\frac bQ<q^2-b+1 .
\]
If $\delta=q^2-b$, then $m\ge Q\delta/q=(N-b-1)-b/q>N-b-2$. So $m=N-b-1$,
and every other point lies in an edge with $x$. Then every point lies on an
edge, and the same argument applies to it. Therefore $d_H(xy)\ge q^2-b$ for
all distinct $x,y\in V$, and at most $(N-b-2)-(q^2-b)=q-1$ other points $z$
have $xyz\notin H$.
\end{proof}

From now on, unless something else is said, $H$ is a nonempty $3$-graph on a
set $V$ of $N-b$ points that satisfies \eqref{eq:H}. By
Lemma~\ref{lem:pairs} every pair of points lies in at least $q^2-b$ edges,
and $|C_{xy}|\le Q$ for all distinct $x,y\in V$. So a closed
non-neighbourhood in a link has at most $q$ vertices. The same is true of an
independent set, because it is contained in the closed non-neighbourhood of
each of its vertices.

Let $F\subseteq V$ be a set of $Q$ points, and let $x\in F$. We say that $F$
is a \emph{candidate} with \emph{centre} $x$ if no edge of $H$ inside $F$
contains $x$. In this case $F\subseteq C_{xy}$ for every
$y\in F\setminus\{x\}$, and since $|C_{xy}|\le Q$,
\begin{equation}\label{eq:centre}
 C_{xy}=F\qquad\text{for every centre $x$ of $F$ and every }
 y\in F\setminus\{x\}.
\end{equation}
So a candidate is determined by one of its centres and any other of its
points. The points of a candidate that are not centres are its \emph{leaves}.
A candidate without leaves is called a \emph{full line}. Thus a full line is
a set of $Q$ points that contains no edge of $H$. A candidate with leaves is
\emph{inconsistent}. We write $f_x$ for the number of candidates with centre
$x$, $g_x$ for the number of full lines through $x$, and $a_x=f_x-g_x$ for
the number of inconsistent candidates with centre $x$.

The candidates with centre $x$ are the sets $S\cup\{x\}$, where $S$ is an
independent set of size $q$ in $G_x$. The closed non-neighbourhood of each
vertex of such a set $S$ contains $S$ and has at most $q$ elements, so it
equals $S$. Hence every vertex of $S$ is adjacent in $G_x$ to all vertices
outside $S$. We say that $S$ is \emph{complete} to the other vertices. It
follows that two different independent sets of size $q$ are disjoint.

If $D$ is a full line and $x\notin D$, then for distinct $y,z\in D$ we have
$C_{yz}=D$ by \eqref{eq:centre}, and therefore $xyz\in H$. In other words,
\begin{equation}\label{eq:clique}
 \text{a full line $D$ is a clique with $Q$ vertices in the link of every
 point }x\notin D.
\end{equation}

\begin{lemma}[Full lines and candidates]\label{lem:meet}
Let $q\ge2$ and $0\le b<q$ be integers, and let $H$ be a nonempty $3$-graph on
$N-b$ points that satisfies \eqref{eq:H}. If $D$ is a full line and $F\ne D$
is a candidate, then $|D\cap F|=1$. In particular, two different full lines
have exactly one common point.
\end{lemma}
\begin{proof}
Let $x$ be a centre of $F$. If $x\in D$, then $D\setminus\{x\}$ and
$F\setminus\{x\}$ are different independent sets of size $q$ in $G_x$. They
are disjoint, and $D\cap F=\{x\}$. Suppose that $x\notin D$. By
\eqref{eq:clique}, $D$ is a clique in $G_x$, so it has at most one vertex in
the independent set $S=F\setminus\{x\}$. If it had none, a vertex of $S$
together with $D$ would be a clique with $Q+1$ vertices in $G_x$.
\end{proof}

\section{The link criterion}\label{sec:criterion}

\subsection{Full parts are consistent}

Let $x$ be a point whose link is $Q$-partite, and choose a partition of
$V\setminus\{x\}$ into $Q$ independent sets of $G_x$. We call these sets the
\emph{parts} at $x$. The \emph{deficit} of a part $P$ is $d_P=q-|P|\ge0$. The
deficits at $x$ have the sum $qQ-(N-b-1)=b<q$, so no part is empty. A vertex
of $P$ has at most $d_P$ non-neighbours outside $P$, because its closed
non-neighbourhood contains $P$.

An independent set $S$ of size $q$ in $G_x$ is complete to the other
vertices. It therefore contains every part that it meets, and it is a union
of parts. A union of two or more parts of total size $q$ would have total
deficit at least $q$. Hence $S$ is a part. So the candidates with centre $x$
are the sets $P\cup\{x\}$ with $d_P=0$. At most $b$ parts have positive
deficit, and therefore $f_x\ge Q-b\ge2$. For $y\ne x$ let $L_x(y)$ be the
union of $\{x\}$ and the part at $x$ that contains $y$. If all links are
$Q$-partite, this will turn out to be the set $L_{xy}$ in \eqref{eq:trace}.
We use the following fact.
\begin{equation}\label{eq:meetpart}
 \text{If $D$ is a full line and $D\ne L_x(y)$, then $|D\cap L_x(y)|=1$.}
\end{equation}
Indeed, if $x\in D$, then $D\setminus\{x\}$ is a part at $x$ that does not
contain $y$, and $D\cap L_x(y)=\{x\}$. If $x\notin D$, then by
\eqref{eq:clique} $D$ is a clique with $Q$ vertices in $G_x$ and has exactly
one vertex in each of the $Q$ parts.

In the rest of this subsection every link of $H$ is $Q$-partite, and a
partition has been chosen at every point. A part $P$ of deficit zero at $x$
gives the candidate $P\cup\{x\}$, which looks like a full line from $x$. The
next lemma says that it looks the same from each of its points.

\begin{lemma}[Full parts are consistent]\label{lem:full}
Let $q\ge2$ and $0\le b<q$ be integers, and let $H$ be a nonempty $3$-graph
on $q^2+q+1-b$ points that satisfies \eqref{eq:H} and all of whose links are
$(q+1)$-partite. If a set $F$ of $q+1$ points has a point that lies in no
edge of $H$ inside $F$, then $F$ contains no edge of $H$. In other words,
every candidate is a full line.
\end{lemma}
\begin{proof}
Suppose that there are inconsistent candidates. We first study how a leaf of
such a candidate sees the centres. This shows that a leaf of one candidate is
the centre of many others. A weighted count of the occurrences of points as
leaves and as centres then leads to a contradiction.

Call a point $y$ \emph{positive} if $g_y>0$ and \emph{zero} if $g_y=0$. For an
inconsistent candidate $F$ let $s$ be the number of its centres, of which $r$
are zero and $c$ are positive, and let $t$ and $p$ be the numbers of its zero
and positive leaves. Put $R=p+c$, the number of positive points of $F$. Then
$Q=s+t+p$.

\emph{Step 1. The parts at a leaf.} Let $y$ be a leaf of $F$, let $x$ be a
centre, and let $P$ be the part at $y$ that contains $x$. For $w\in P$ we have
$xyw\notin H$, so $w\in C_{xy}=F$. Thus $P\subseteq F\setminus\{y\}$. Put
$u=d_P$. If $u=0$, then $F=P\cup\{y\}$ and $y$ is a centre. So $u\ge1$, and
there is a point $z\in F\setminus(P\cup\{y\})$. Let $d$ be the deficit of the
part at $y$ that contains $z$. In $G_y$ the vertex $z$ has at most
$d\le b-u$ non-neighbours outside its own part, so it is adjacent to at least
$|P|-(b-u)=q-b\ge1$ points of $P$. In particular $z$ is not a centre. This
holds for every such $z$, so all centres of $F$ lie in $P$. In $G_y$ the
vertex $z$ is adjacent to none of the $s$ centres, and they lie outside its
part, so $d\ge s$. Besides the parts of $x$ and $z$, at most $b-u-d$ parts at
$y$ have positive deficit, and therefore
\begin{equation}\label{eq:leafbound}
 f_y\ \ge\ Q-2-b+u+d\ \ge\ q-b+s\ >\ s .
\end{equation}

Next, $g_z=0$. Indeed, a full line through $z$ has only $z$ in common with $F$
by Lemma~\ref{lem:meet}. It avoids $y$, and as a clique with $Q$ vertices in
$G_y$ it has a vertex in $P\subseteq F\setminus\{z\}$, a contradiction. So
all positive points of $F$ other than $y$ lie in $P$, which is independent in
$G_y$. Therefore
\begin{equation}\label{eq:twopos}
 \text{no edge of $H$ inside $F$ contains two positive points,}
\end{equation}
since all points of such an edge are leaves, and we can take its third point
for $y$. Because $F$ contains an edge, it follows that $t\ge2$.

If the leaf $y$ itself is positive, then by \eqref{eq:twopos} the point $z$
above is also non-adjacent in $G_y$ to the other $p-1$ positive leaves. They
and the $s$ centres lie in $P$. Hence $d\ge s+p-1=q-t$, and the first
inequality in \eqref{eq:leafbound} gives
\begin{equation}\label{eq:posleaf}
 f_y\ \ge\ Q-t\qquad\text{for every positive leaf $y$ of $F$.}
\end{equation}

\emph{Step 2. How often a point is a leaf.} A point $y$ is a leaf of at most
$Q-f_y$ inconsistent candidates. To see this, choose a centre $x_i$ in each
candidate $F_i$ of which $y$ is a leaf. If $x_i=x_j$, then
$F_i=C_{x_iy}=F_j$. If $x_i\ne x_j$ are not adjacent in $G_y$, then
$x_j\in C_{x_iy}=F_i$ and $x_i\in F_j$, so $F_i=C_{x_ix_j}=F_j$. So the
centres chosen for different candidates are pairwise adjacent in $G_y$ and
lie in different parts. By Step~1 each of these parts has positive deficit,
and there are $Q-f_y$ parts with positive deficit.

\emph{Step 3. Other candidates with a centre in $F$.} Let $y\in F$ and let
$F'\ne F$ be a candidate with centre $y$. Then $F\cap F'=\{y\}$. If $y$ is a
centre of $F$, then $F\setminus\{y\}$ and $F'\setminus\{y\}$ are different
parts at $y$. If $y$ is a leaf, then by Step~1 all points of
$F\setminus\{y\}$ lie in parts of positive deficit, while
$F'\setminus\{y\}$ is a part of deficit zero.

\emph{Step 4. Weights.} Choose an inconsistent candidate $F_0$ with the
smallest number $h$ of positive points, and put $\alpha=(Q-h)/Q$. As
$t\ge2$, we have $\alpha>0$. Let $\omega_y=1$ for zero points and
$\omega_y=\alpha$ for positive points. By Step~1 there is a part of positive
deficit at every leaf $y$ of an inconsistent candidate, so $f_y<Q$. For every
inconsistent $F$ put
\[
 U_F=\sum_{y\text{ leaf of }F}\frac{\omega_ya_y}{Q-f_y}
    -\sum_{x\text{ centre of }F}\omega_x .
\]
In $\sum_FU_F$ a point $y$ occurs $a_y$ times as a centre and, by Step~2, at
most $Q-f_y$ times as a leaf. Hence
\begin{equation}\label{eq:UFneg}
 \sum_FU_F\le0 .
\end{equation}
We now bound $U_F$ from below. At a zero leaf, $a_y=f_y>s$ by
\eqref{eq:leafbound}, so the contribution is larger than
$s/(Q-s)=s/(p+t)$. At a positive leaf,
\[
 \frac{a_y}{Q-f_y}=\frac{f_y-g_y}{Q-f_y}\ge\frac{Q-t-g_y}{t}
\]
by \eqref{eq:posleaf}, because the quotient increases with $f_y$. Since
there are $t\ge2$ zero leaves, this gives
\begin{align}
 U_F&>\frac{ts}{p+t}+\frac{\alpha p(Q-t-h)}t-r-\alpha c
      +\frac\alpha t\sum_{y\text{ positive leaf}}(h-g_y)\notag\\
    &=\frac{(Qp-h(p+t))^2}{Qt(p+t)}+\frac{h(R-h)}Q
      +\frac\alpha t\sum_{y\text{ positive leaf}}(h-g_y).
      \label{eq:UFpos}
\end{align}
For the equality substitute $r=Q-t-R$, $c=R-p$, $s=Q-t-p$ and
$\alpha=(Q-h)/Q$. Without the last sum both lines are then equal to
\[
 \frac{Qp^2}{t(p+t)}-\frac{2hp}t+\frac{h^2p}{Qt}+\frac{hR}Q .
\]

\emph{Step 5. The sum is positive.} By the choice of $F_0$ we have $R\ge h$,
so only the last sum in \eqref{eq:UFpos} can be negative. Let $y\notin F_0$.
By Lemma~\ref{lem:meet} the full lines through $y$ meet $F_0$ in distinct
points, and these points are positive. Hence $g_y\le h$. So $g_y>h$ is
possible only for the $h$ positive points of $F_0$. Let
$M=\max\{0,\max_yg_y-h\}$. If $M=0$, all $U_F$ are positive, which
contradicts \eqref{eq:UFneg}.

Let $M>0$. A point $y$ with $g_y>h$ is a leaf of at most $Q-f_y$ candidates,
and $t\ge Q-f_y$ in each of them by \eqref{eq:posleaf}. Together these
candidates contribute at least $-\alpha M$ through $y$, and all negative
contributions add up to at least $-\alpha hM$. To compensate for them, choose
$y_*\in F_0$ with $g_{y_*}=h+M$, and let $x$ be one of the $Q-h$ zero points
of $F_0$. Since $f_x\ge2$ and $g_x=0$, there is an inconsistent candidate
$F_x\ne F_0$ with centre $x$. By Step~3, $F_x\cap F_0=\{x\}$. So the
candidates $F_x$ are different for different $x$, and none of them contains
$y_*$. By Lemma~\ref{lem:meet} the $h+M$ full lines through $y_*$ meet $F_x$
in distinct positive points, and $F_x$ has at least $h+M$ positive points.
Its second term in \eqref{eq:UFpos} is at least $hM/Q$. Summing over the
$Q-h$ choices of $x$ gives at least $(Q-h)hM/Q=\alpha hM$. Thus
$\sum_FU_F>0$, which contradicts \eqref{eq:UFneg}.
\end{proof}

\subsection{Adding the missing points}

A \emph{linear space} consists of points and lines, which are sets of points,
such that any two points lie on exactly one line and every line has at least
two points. If every point lies on exactly $Q$ lines, it is also called a
$(Q,1)$-design. We say that a linear space with point set $V$ \emph{extends}
to a projective plane $\Pi$ if $V$ is a set of points of $\Pi$ and the lines
of the space are the sets $\ell\cap V$ with at least two points, where $\ell$
runs through the lines of $\Pi$. Once the parts at different points are known
to agree, they will form a linear space on $V$ with $Q$ lines through every
point. The next lemma completes such a space to a plane. The existence part
is due to Vanstone and de Witte, see \cite[Theorem~1.2]{stinson}, and adding a
point to a line that lacks exactly one point is also the method of Sun
\cite[Lemma~A.1]{sun}. Since the space has $N-b\ge q^2+2$ points, existence and
uniqueness are also contained, in dual form, in the results of Dow quoted in
Section~\ref{subsec:earlier}.

\begin{lemma}[Adding the missing points]\label{lem:fill}
Let $q\ge2$ and $0\le b<q$ be integers. A linear space on $q^2+q+1-b$ points
in which every point lies on exactly $q+1$ lines extends to a projective
plane of order $q$ by the addition of $b$ points. The extension is unique up
to an isomorphism that fixes the given points.
\end{lemma}
\begin{proof}
No line contains all points, since there are $Q\ge3$ lines through each
point. Joining a point outside a line $L$ to the points of $L$ gives
$|L|\le Q$. Put $e_L=Q-|L|$. At any point the sum of the deficits $e_L$ of
the lines through it is $Q\cdot q-(N-b-1)=b$. At most $b<Q$ of the $Q$ lines
through a point have positive deficit, so there is a line $D$ with $Q$
points. A point outside $D$ is joined to the points of $D$ by $Q$ different
lines, and these are all its lines. So every line meets $D$, and there are
$1+qQ=N$ lines. Counting incidences and summing the pointwise deficits gives
\[
 \sum_L e_L=bQ,\qquad \sum_L |L|e_L=b(N-b),\qquad
 \sum_L e_L(e_L-1)=b(b-1).
\]
The third sum follows from the first two, because $e_L^2=Qe_L-|L|e_L$. For
$b>0$ it is smaller than the first. Since $e(e-1)\ge e$ for $e=0$ and for
every integer $e\ge2$, there is a line of deficit one. Let $L_0$ be such a
line. It has $q$ points, and each of them lies on $q$ other lines, so $L_0$
meets $q^2$ of the other $N-1$ lines and is disjoint from $q$ lines. A point
outside $L_0$ is joined to the points of $L_0$ by $q$ lines, and its remaining
line is disjoint from $L_0$. Hence $L_0$ and the $q$ lines disjoint from it
partition the point set. None of them has $Q$ points, because a line with $Q$
points meets every line. Add a new point and put it on just these $Q$ lines.
Any two points still lie on exactly one line, every point lies on $Q$ lines,
and there is one point less missing. In every extension to a projective plane
of order $q$ the line $L_0$ receives exactly one new point, and every line
disjoint from $L_0$ has to pass through this point. So the step is forced.
Repeat it until $b=0$.

All lines then have $Q$ points, and every line meets every other line. The
sides of a triangle contain $3q$ points, and $N-3q=(q-1)^2$ points lie on none
of them. So there are four points no three of which are collinear, and we
have obtained a projective plane of order $q$.
\end{proof}

\subsection{Proof of the link criterion}

Full lines agree at all their points by Lemma~\ref{lem:full}. The parts of
smaller size remain. We compare them by counting the full lines through a
point on which two centres disagree.

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Suppose first that $H$ has an embedding in a projective plane $\Pi$ of order
$q$. The lines of $\Pi$ through the image of $x$ divide $V\setminus\{x\}$
into $Q$ sets. An edge $xyz$ of $H$ has a noncollinear image, so these sets
are independent in $G_x$.

Conversely, suppose that every link is $Q$-partite. Then no link contains
$K_{Q+1}$, and $H$ satisfies \eqref{eq:H}. Choose a partition at every point
as above. We show that
\begin{equation}\label{eq:agree}
 L_x(y)=L_y(x)\qquad\text{for all distinct }x,y\in V .
\end{equation}
Suppose that this fails. Among all sets $L_x(y)$ with $L_x(y)\ne L_y(x)$
choose one of maximum size, $A=L_x(y)$, and put $A'=L_y(x)$ and $d=Q-|A|$. If
$d=0$, then $A$ is a candidate with centre $x$, hence a full line by
Lemma~\ref{lem:full}. Then $A\setminus\{y\}$ is an independent set of size
$q$ in $G_y$ that contains $x$. So it is a part at $y$, and $A'=A$. Therefore
$d\ge1$. Since $|A|\ge|A'|$ and $A\ne A'$, there is a point
$z\in A\setminus A'$, and $z\ne x,y$. We have $L_x(z)=A$. By the choice of
$A$, the set $L_z(x)$ has at most $|A|$ points, whether or not it is equal to
$L_x(z)$. So the part at $z$ that contains $x$ has deficit at least $d$. At
most $b-d$ other parts at $z$ have positive deficit, and by
Lemma~\ref{lem:full}
\[
 g_z=f_z\ge Q-1-(b-d)=q-b+d>d .
\]
A full line through $z$ is different from $A'$, because $z\notin A'$, and
from $A$, because $|A|<Q$. By \eqref{eq:meetpart} it meets $A'$ in one point
and $A$ only in $z$. So the full lines through $z$ meet $A'$ in distinct
points of $A'\setminus A$. But $A$ and $A'$ are contained in $C_{xy}$, and
$|A'\setminus A|\le|C_{xy}|-|A|\le Q-|A|=d$. This contradiction proves
\eqref{eq:agree}.

Let $L=L_x(y)$ and let $u,v\in L$ be distinct. If $u=x$, then $L_u(v)=L$ by
definition. If $u\ne x$, then $L=L_x(u)=L_u(x)$ contains $v$, and again
$L_u(v)=L$. So any two points of $L$ determine $L$. Hence the sets $L_x(y)$
are the lines of a linear space on $V$ with exactly $Q$ lines through each
point, and Lemma~\ref{lem:fill} extends it to a projective plane of order
$q$. If $x,y,z\in V$ lie on a common line, then $y$ and $z$ lie in the same
part at $x$ and $xyz\notin H$. So every edge of $H$ is noncollinear.

We prove uniqueness. The partitions above were arbitrary. If we change the
partition at one point $x$ only, then \eqref{eq:agree} still gives
$L_x(y)=L_y(x)$, and the right-hand side has not changed. So the partition at
$x$ is unique. In an arbitrary embedding in a projective plane of order $q$
every line of the plane contains at least $Q-b\ge2$ points of $V$, and the
lines through a point induce the unique partition of its link. So every
embedding gives the same linear space on $V$, and the plane is unique by
Lemma~\ref{lem:fill}.

It remains to prove \eqref{eq:trace}. A set $D$ of $Q$ points belongs to
$\mathcal D$ exactly when it contains no edge of $H$, so $\mathcal D$ is the
set of full lines. Let $L=L_x(y)$, and recall that $L\subseteq C_{xy}$. Let
$D\in\mathcal D$ and $D\cap C_{xy}=\{z\}$. Then $D\ne L$, and $D$ meets $L$ by
\eqref{eq:meetpart}, so $z\in L$. Conversely, let $z\in L$ and put
$e=Q-|L|$. If $e=0$, then $C_{xy}=L$, and we can take any full line
$D\ne L$ through $z$, which exists because $g_z=f_z\ge2$. If $e\ge1$, then
$L\setminus\{z\}$ is a part at $z$ of deficit $e$, and at least
$Q-1-(b-e)=q-b+e$ full lines pass through $z$. They meet $L$ only in $z$, and
they have no other point in common. At most $|C_{xy}\setminus L|\le e$ of them
contain a point of $C_{xy}\setminus L$, so at least $q-b\ge1$ of them meet
$C_{xy}$ only in $z$.
\end{proof}

\subsection{A test for embeddability}\label{subsec:test}

Let $H$ be a nonempty $3$-graph on $N-b$ points with
$\delta_2^+(H)\ge q^2-b$. Compute all sets $C_{xy}$, the family $\mathcal D$
and the sets $L_{xy}$ in \eqref{eq:trace}. Every member of $\mathcal D$ is one
of the sets $C_{xy}$, so this takes polynomial time. Then check whether the
sets $L_{xy}$ are the lines of a linear space with exactly $Q$ lines through
each point, and whether none of them contains an edge of $H$.

If both checks succeed, Lemma~\ref{lem:fill} extends the linear space to a
projective plane of order $q$, and every edge of $H$ is noncollinear in this
plane. The proof of the lemma adds the missing points one at a time and
constructs the plane. Conversely, if $H$ has an embedding, then both checks
succeed by Theorem~\ref{thm:criterion}, since the sets $L_{xy}$ are the
intersections of $V$ with the lines of the plane. The presence of $K_{Q+1}$
in a link does not have to be tested in advance.

\subsection{Triples that can be dropped}\label{subsec:omit}

\begin{proof}[Proof of Theorem~\ref{thm:omit}]
For distinct $x,y\in V$ let $e_{xy}$ be the number of points of $B$ on the
line through $x$ and $y$. This line has $Q-e_{xy}$ points in $V$, so
\[
 d_H(xy)=(N-b)-(Q-e_{xy})-d_{\mathcal E}(xy)
        =q^2-b+e_{xy}-d_{\mathcal E}(xy).
\]
If $d_{\mathcal E}(xy)\le e_{xy}$ for all $x,y$, then $H$ is nonempty and
$\delta_2^+(H)\ge q^2-b$. Conversely, suppose that $H$ is nonempty and
$\delta_2^+(H)\ge q^2-b$. The links of $H$ are $Q$-partite and contain no
$K_{Q+1}$. By Lemma~\ref{lem:pairs} every pair lies in an edge, so
$d_H(xy)\ge q^2-b$ for all $x,y\in V$, and $d_{\mathcal E}(xy)\le e_{xy}$.

The plane has $N\binom Q3$ collinear triples. A point lies in $Q\binom q2$ of
them, two points lie in $q-1$ of them, and $B$ contains $t(B)$ of them. By
inclusion and exclusion the number of collinear triples in $V$ is
\[
 N\binom Q3-bQ\binom q2+(q-1)\binom b2-t(B),
\]
and \eqref{eq:count} follows. If $xyz\in\mathcal E$, then each of the lines
$xy$, $yz$, $zx$ contains a point of $B$. These points are distinct, since
two of the three lines meet only in $x$, $y$ or $z$, which are not in $B$.
Hence $b\ge3$. For $b\ge3$ we have $t(B)\le\binom b3$ with equality exactly
when $B$ is collinear, and this proves the last assertion.
\end{proof}

For every $b\ge3$ there are deletions after which a triple can be dropped.
Let $xyz$ be a noncollinear triple of $\Pi$, and let $B$ consist of one point
other than the vertices on each side of the triangle $xyz$ and of $b-3$
further points different from $x$, $y$ and $z$. Then $\mathcal E=\{xyz\}$
satisfies the condition of Theorem~\ref{thm:omit}.

\section{Dense links}\label{sec:dense}

In this section and the next two we prove Theorem~\ref{thm:auto}. No partition
of the links is given now. What we know is that in the complement of a link
every closed neighbourhood has at most $q$ vertices and no independent set
has more than $Q$ vertices. If $2b\le q$, it follows that the vertex set of
this complement is the disjoint union of $q-1$ cliques and a set without three
pairwise non-adjacent vertices. For $2b<q$ this is contained in a theorem of
Goddard and Lyle \cite{gl}. We give a proof that includes the boundary case
$2b=q$.

\begin{lemma}[Removing clique components]\label{lem:decomp}
Let $j\ge3$ be an integer and $\sigma>0$. Let $Y$ be a graph with
independence number at most $j$ and at least $(2j-1)\sigma$ vertices, in which
every closed neighbourhood has at most $2\sigma$ vertices. If no edge of $Y$
can be deleted without creating an independent set of size $j+1$, then some
component of $Y$ is a clique. Consequently, if $G$ is a graph on at least
$(2j-1)\sigma$ vertices whose complement has independence number at most $j$
and no closed neighbourhood with more than $2\sigma$ vertices, then the vertex
set of $G$ is the disjoint union of $j-2$ independent sets of $G$ and a set
that induces a triangle-free graph in $G$.
\end{lemma}
\begin{proof}
Let $m$ be the number of vertices of $Y$, write $B(x)$ for the closed
neighbourhood of $x$, and let $I$ be a largest clique, with $a$ vertices.
Suppose that $I$ is not a component. Then there is an edge $xw$ with $x\in I$
and $w\notin I$, and $a<|B(x)|\le2\sigma$.

An independent set of at most $j-2$ vertices can be enlarged, because the
closed neighbourhoods of its vertices cover at most $(j-2)2\sigma<m$ vertices.
Let $U$ be an independent set of size $j-1$. The vertices outside
$\bigcup_{u\in U}B(u)$ form a clique, since two non-adjacent ones would give
an independent set of size $j+1$. Hence
\begin{equation}\label{eq:excess}
 \sum_{u\in U}|B(u)|-\Bigl|\bigcup_{u\in U}B(u)\Bigr|
 \le 2\sigma(j-1)-(m-a)\le a-\sigma<\frac a2 .
\end{equation}
We call the left-hand side the \emph{excess} of $U$. A vertex that lies in
$i\ge1$ of the sets $B(u)$ contributes $i-1$ to it.

Deleting $xw$ creates an independent set of size $j+1$ that contains $x$ and
$w$. Let $S$ be this set without $x$. In $Y$ it is an independent set of size
$j$, and $x$ is adjacent to $w$ and to no other vertex of $S$. Thus $S$ is
disjoint from $I$. Since $S$ is a largest independent set, every vertex of
$I$ has a neighbour in $S$.

\emph{The case $j\ge4$.} For $v\in S$ let $f(v)=|I\cap B(v)|$. As $I$ is a
largest clique, $v$ has a non-neighbour $y\in I$. Enlarge $\{v,y\}$ to an
independent set of size $j-1$. Since $I\subseteq B(y)$, its excess is at
least $f(v)$, and $f(v)<a/2$ by \eqref{eq:excess}. So two distinct vertices
$u,v\in S$ have a common non-neighbour $y\in I$. Enlarge $\{u,v,y\}$ to an
independent set of size $j-1$. Now \eqref{eq:excess} gives
$f(u)+f(v)<a/2$. Finally let $v\in S\setminus\{w\}$. The set
$(S\setminus\{v,w\})\cup\{x\}$ is independent and has size $j-1$. Every
vertex of $I$ lies in $B(x)$, and if it is adjacent neither to $v$ nor to
$w$, then it also lies in $B(u)$ for some $u\in S\setminus\{v,w\}$. So the
excess is at least $a-f(v)-f(w)>a/2$, a contradiction.

\emph{The case $j=3$.} The set $S$ is no longer needed, and $w$ is no longer
fixed. For $u\in I$ put $E_u=B(u)\setminus I$. Suppose that
$E_u\ne\emptyset$, let $w$ be any vertex of $E_u$, and let $v\in I$ be a
non-neighbour of $w$, which exists because $I$ is a largest clique. Deleting
$uw$ creates an independent set $\{u,w,p,p'\}$. The vertices outside
$B(p)\cup B(p')$ form a clique with at least $m-4\sigma\ge\sigma$ vertices that
contains $u$ and $w$. Hence $|B(u)\cap B(w)|\ge\sigma$. Since $v$ and $w$ are
not adjacent, the vertices outside $B(u)\cup B(v)\cup B(w)$ form a clique as
well. Therefore
\[
 5\sigma\le m\le|B(u)|+|B(v)\setminus B(u)|+|B(w)\setminus B(u)|+a
  \le2\sigma+(2\sigma-a)+\sigma+a=5\sigma .
\]
So equality holds everywhere. We obtain $m=5\sigma$ and
$|B(u)|=|B(v)|=|B(w)|=2\sigma$, $B(u)\cap B(v)=I$, the set $B(u)\cap B(w)$ is
a clique with $\sigma$ vertices, and $B(v)\cap B(w)\subseteq B(u)$.

Fix $u\in I$ with $E_u\ne\emptyset$. By $B(u)\cap B(v)=I$, a vertex $v\in I$
that is not adjacent to one vertex of $E_u$ is adjacent to none. So all
vertices of $E_u$ have the same set $J_u$ of neighbours in $I$. For
$u'\in J_u$ we have $I\cup E_u\subseteq B(u')$, and
$|B(u')|\le2\sigma=|B(u)|$ gives $B(u')=B(u)$. For $v\in I\setminus J_u$ we
have $|B(v)|=2\sigma>a$, so $E_v\ne\emptyset$. Hence $I$ is divided into
classes $J_1,\dots,J_l$ of vertices with the same closed neighbourhood. Let
$E_i$ be the common set of neighbours outside $I$ for the class $J_i$. Then
$|E_i|=e$ with $e=2\sigma-a>0$. There are at least two classes, because $I$ is
a largest clique. The sets $E_i$ are disjoint by $B(u)\cap B(v)=I$, and there
are no edges between two of them by $B(v)\cap B(w)\subseteq B(u)$. For
$w\in E_i$ and $u\in J_i$ the clique $B(u)\cap B(w)$ consists of $J_i$ and the
closed neighbourhood of $w$ in $Y[E_i]$. So every closed neighbourhood in
$Y[E_i]$ is a clique with $\sigma-|J_i|$ vertices, and the components of
$Y[E_i]$ are cliques of this size.

Vertices chosen from different components of the graphs $Y[E_i]$ form an
independent set, so there are at most three components in total, and
$l\le3$. Suppose that $l=2$, and let $Y[E_i]$ have $k_i$ components. The sizes
$e/k_1$ and $e/k_2$ have the sum $2\sigma-a=e$. Hence $k_1=k_2=2$, which is
too many. So $l=3$ and each $E_i$ is a clique. Now $|J_i|=\sigma-e$, and
$3(\sigma-e)=a=2\sigma-e$ gives $e=\sigma/2$.

The remaining $5\sigma-a-3e=2\sigma$ vertices have no neighbour in $I$. Choose
$w_i\in E_i$ for $i=1,2,3$. Every remaining vertex $r$ is adjacent to at
least two of them. Otherwise $r$, two of the vertices $w_i$ and a vertex of
the third class $J_i$ would form an independent set of size four. So there
are at least $4\sigma$ edges between $\{w_1,w_2,w_3\}$ and the remaining
vertices. But $|B(w_i)|=2\sigma$, and $\sigma$ vertices of $B(w_i)$ lie in
$J_i\cup E_i$, so there are at most $3\sigma$ such edges. This contradiction
proves the first assertion.

For the second assertion, delete edges from the complement of $G$ as long as
no independent set of size $j+1$ appears. The result has a component that is
a clique. Remove this component. The independence number drops by one and at
most $2\sigma$ vertices are lost, so the conditions hold with $j-1$ in place
of $j$. Repeat this until the bound on the independence number is two. The
$j-2$ cliques that have been removed are independent sets in $G$. The
remaining vertices contain no independent set of size three in the complement
of $G$, which means that they contain no triangle of $G$.
\end{proof}

The triangle-free graph that remains is bipartite if its minimum degree is
large. This is the first case of a theorem of Andr\'asfai, Erd\H os and S\'os
\cite{aes}, who also determined the graphs with equality. We include a short
proof of both parts.

\begin{lemma}[Triangle-free nonbipartite graphs]\label{lem:odd}
A triangle-free nonbipartite graph on $t$ vertices has minimum degree at most
$2t/5$. If equality holds, its vertex set is the disjoint union of five
independent sets of size $t/5$, arranged in a cycle, such that two vertices
are adjacent if and only if they lie in consecutive sets.
\end{lemma}
\begin{proof}
Let $C$ be a shortest odd cycle and let $l\ge5$ be its length. It has no
chord. Suppose that a vertex $v$ outside $C$ has three or more neighbours on
$C$. They divide $C$ into paths of total length $l$, and each path has length
at least two because there are no triangles. One of the lengths is odd, and
it is at most $l-4$ because there are at least two other paths. Together with
$v$ this path forms an odd cycle of length at most $l-2$, a contradiction. So
every vertex has at most two neighbours on $C$. Let $\delta$ be the minimum
degree. Summing the degrees on the cycle gives $l\delta\le2t$, and
$\delta\le2t/5$.

Equality forces $l=5$ and two neighbours on $C$ for every vertex, and all
vertices of $C$ have degree $2t/5$. The two neighbours on $C$ of a vertex are
not adjacent. Classify the vertices by the common middle point of the two-edge
path between these neighbours on the cycle. Only consecutive classes may be
joined by edges. Indeed, for vertices in the same class or in classes at
distance two there is a common neighbour on the cycle. A vertex of $C$ is
adjacent exactly to the vertices of the two classes next to its own, so the
sizes of these two classes add up to $2t/5$. These five equations show that
all classes have size $t/5$. Since all degrees are at least $2t/5$, every
vertex is adjacent to all vertices of the two classes next to its own.
\end{proof}

We now combine the two lemmas. The set $T_x$ in the next lemma is the
triangle-free remainder when it is not bipartite, and $c_x$ measures how much
smaller than two parts of size $q$ it is.

\begin{lemma}[Structure of a link]\label{lem:shape}
Let $q\ge2$ and $b\ge0$ be integers with $2b\le q$, and let $H$ be a nonempty
$3$-graph on a set $V$ of $N-b$ points that satisfies \eqref{eq:H}. For every
$x\in V$ the set $V\setminus\{x\}$ has a partition of one of the following
two kinds.
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\alph{enumi})}}
\item It is divided into $Q$ independent sets of $G_x$.
\item It is divided into $q-1$ independent sets of $G_x$ and a set $T_x$ for
which $G_x[T_x]$ is triangle-free and not bipartite.
\end{enumerate}
Fix such a partition for every $x$, and call its independent sets the
\emph{ordinary parts} at $x$. Put $c_0=\lceil q/3\rceil$ and, in case
\textup{(b)}, $c_x=2q-|T_x|$.
\begin{enumerate}
\item Every independent set of size $q$ in $G_x$ is an ordinary part, and the
number $f_x$ of these sets satisfies
\begin{equation}\label{eq:fshape}
 f_x\ge Q-b\ \text{ in case \textup{(a)}},\qquad
 f_x\ge q-1-b+c_x\ \text{ in case \textup{(b)}}.
\end{equation}
\item Let $D\subseteq V\setminus\{x\}$ be a full line, that is, a set of $Q$
points that contains no edge of $H$. Then $D$ has exactly one point in each
ordinary part. In case \textup{(b)} its other two points lie in $T_x$ and are
adjacent in $G_x$.
\item In case \textup{(b)},
\begin{equation}\label{eq:shape}
 c_0\le c_x\le b,\qquad \sum_{P\ \mathrm{ordinary}}(q-|P|)=b-c_x,
\end{equation}
every vertex of $T_x$ has at least $q-c_x$ and at most $q-1$ neighbours in
$T_x$, and it has at most $c_x-1$ non-neighbours outside $T_x$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the complement of $G_x$ every closed neighbourhood has at most $q$
vertices, and the independence number is at most $Q$. The number of vertices
is $qQ-b\ge(2Q-1)q/2$. So Lemma~\ref{lem:decomp} applies with $j=Q$ and
$\sigma=q/2$, and gives $q-1$ independent sets and a set that induces a
triangle-free graph. If this graph is bipartite, we divide the set into two
independent sets and obtain a partition as in (a). Otherwise we have a
partition as in (b). In case (a) the assertions (i) and (ii) were proved at
the beginning of Section~\ref{sec:criterion}.

In case (b) the sum in \eqref{eq:shape} is
$(q-1)q-(qQ-b-|T_x|)=b-c_x$, and it is not negative. A vertex of $T_x$ has at
most $q-1$ non-neighbours, so it has at least $|T_x|-q=q-c_x$ neighbours in
$T_x$. By Lemma~\ref{lem:odd}, $q-c_x\le\frac25(2q-c_x)$, which means
$3c_x\ge q$. This proves \eqref{eq:shape}.

Let $S$ be an independent set of size $q$. As before, $S$ is complete to the
other vertices. Suppose that $S$ meets $T_x$. Since $G_x[T_x]$ is not
bipartite, $T_x\setminus S$ contains an edge, and this edge forms a triangle
with a vertex of $S\cap T_x$, a contradiction. So $S$ is contained in the
union of the ordinary parts and contains each ordinary part that it meets.
Two ordinary parts have together at least $2q-(b-c_x)>q$ vertices. Hence $S$
is an ordinary part. This gives \eqref{eq:fshape}, because at most $b-c_x$
ordinary parts have fewer than $q$ vertices.

The neighbours of a vertex $y\in T_x$ in $T_x$ form an independent set. It has
at most $q-1$ elements, because an independent set of size $q$ does not meet
$T_x$. So the closed non-neighbourhood of $y$ contains at least
$|T_x|-(q-1)=q-c_x+1$ vertices of $T_x$ and at most $c_x-1$ other vertices.
Finally, a full line that avoids $x$ is a clique with $Q$ vertices in $G_x$.
It has at most one vertex in each of the $q-1$ ordinary parts and at most two
in $T_x$, and since $Q=(q-1)+2$, equality holds everywhere.
\end{proof}

\section{Full lines without given partitions}\label{sec:agree}

In this section $2b\le q$, and the partitions are those of
Lemma~\ref{lem:shape}. We prove the analogue of Lemma~\ref{lem:full} without
assuming that the links are $Q$-partite.

\begin{proposition}[Full lines without given partitions]\label{prop:agree}
Let $q\ge2$ and $b\ge0$ be integers with $2b\le q$, and let $H$ be a nonempty
$3$-graph on $q^2+q+1-b$ points that satisfies \eqref{eq:H}. If a set $F$ of
$q+1$ points has a point that lies in no edge of $H$ inside $F$, then $F$
contains no edge of $H$. In other words, every candidate is a full line.
\end{proposition}

The proof follows the one of Lemma~\ref{lem:full}. Every leaf of an
inconsistent candidate receives a weight, and the weights at a point are
bounded by the total deficit $b$. The new feature is that the centres of a
candidate may lie in the triangle-free remainder at one of its leaves.

If $b=0$, case (b) of Lemma~\ref{lem:shape} does not occur, because
$1\le c_0\le c_x\le b$ is impossible. So all links are $Q$-partite and
Lemma~\ref{lem:full} applies. From now on let $b\ge1$, and put $k=q-b$. Then
$k\ge b\ge1$ and $2k\ge q$.

\subsection{Two types of leaves}

Let $F$ be an inconsistent candidate with $s$ centres, and let $x$ be one of
them. For distinct $y,z\in F$ let $h_{yz}$ be the number of edges of $H$
inside $F$ that contain $y$ and $z$, and put $R_{yz}=C_{yz}\setminus F$. Since
$|C_{yz}\cap F|=Q-h_{yz}$ and $|C_{yz}|\le Q$,
\begin{equation}\label{eq:outside}
 |R_{yz}|\le h_{yz}.
\end{equation}
We call the pair $yz$ \emph{large} if $h_{yz}\ge k$, and \emph{small}
otherwise. If $h_{yz}>0$, then $y$ and $z$ are leaves.

Let $y$ be a leaf of $F$. We say that $y$ has type I if $x$ lies in an
ordinary part at $y$, and type II if $x$ lies in $T_y$.

\emph{Type I.} Let $P$ be the ordinary part at $y$ that contains $x$. As in
the proof of Lemma~\ref{lem:full}, $P\subseteq F\setminus\{y\}$. Put
$u=q-|P|$. For $z\in P$ an edge $yzw$ inside $F$ has
$w\notin P\cup\{y\}$, so $h_{yz}\le u$. Let $z\in F\setminus(P\cup\{y\})$.
Then $z$ has at most $b-u$ non-neighbours in $P$. If $z$ lies in another
ordinary part, this follows from the sum of the deficits. If $z\in T_y$, it
follows from part (iii) of Lemma~\ref{lem:shape}, because
$c_y-1<c_y\le b-u$. Hence $h_{yz}\ge|P|-(b-u)=k$. In particular $z$ is not a
centre, and so all centres lie in $P$. Such a point $z$ exists, since
otherwise $y$ would be a centre. It is adjacent to no centre in $G_y$. This
gives $s\le b-u$, and $u\ge1$ because $P\ne F\setminus\{y\}$. Altogether
\begin{equation}\label{eq:typeone}
 1\le u\le b-s<k .
\end{equation}

\emph{Type II.} Since $C_{xy}=F$, the set
$F\setminus\{y\}$ is the closed non-neighbourhood of $x$ in $G_y$. So the set
$A_y=T_y\setminus F$ consists of the neighbours of $x$ in $T_y$, and
$|F\cap T_y|\ge|T_y|-(q-1)>q-c_y$. Let
$z\in F\setminus(T_y\cup\{y\})$. Then $z$ has at most $b-c_y$ non-neighbours
in $T_y$, by the sum of the deficits, and
$h_{yz}\ge q-c_y-(b-c_y)=k$. So $z$ is not a centre, all centres lie in
$T_y$, and if such a point $z$ exists, then $s\le b-c_y$. Now let
$z\in F\cap T_y$ and $z\ne x$.
\begin{itemize}
\item Suppose that $x$ and $z$ have a common neighbour $v$ in $T_y$. All
neighbours of $v$ in $T_y$ are non-adjacent to $x$ and to $z$, since there is
no triangle. They lie in $F$, and there are at least $q-c_y$ of them,
including $z$. Hence $h_{yz}\le q-(q-c_y)=c_y$.
\item Suppose that $x$ and $z$ have no common neighbour in $T_y$. Then all
neighbours of $z$ in $T_y$ lie in $F$, and $h_{yz}\ge q-c_y\ge k$.
\end{itemize}

In both types all centres lie in the same set, $P$ or $T_y$, so the type does
not depend on the choice of $x$. We put $u_y(F)=u$ and $\lambda_y(F)=u$ for a
leaf of type I, and $u_y(F)=c_y$ and $\lambda_y(F)=c_y/2$ for a leaf of type
II. The discussion shows the following.
\begin{equation}\label{eq:small}
 \parbox{0.85\linewidth}{If $y$ is a leaf of $F$ and $yz$ is small, then
 $h_{yz}\le u_y(F)$. Moreover $z$ lies in $P$ if $y$ has type I, and in $T_y$
 if $y$ has type II.}
\end{equation}

Fix a point $y$, and choose a centre in every inconsistent candidate of which
$y$ is a leaf. As in Step~2 of the proof of Lemma~\ref{lem:full}, these
centres are distinct and pairwise adjacent in $G_y$. So each ordinary part at
$y$ contains at most one of them, and $T_y$ contains at most two. The deficits
of the ordinary parts at $y$ have the sum $b$ in case (a) of
Lemma~\ref{lem:shape} and the sum $b-c_y$ in case (b). Therefore
\begin{equation}\label{eq:participation}
 \sum_{F:\ y\text{ leaf of }F}\lambda_y(F)\le b .
\end{equation}
We shall prove that
\begin{equation}\label{eq:target}
 \sum_{y\text{ leaf of }F}\lambda_y(F)\,a_y>b\,s(F)
\end{equation}
for every inconsistent candidate $F$ with $s(F)$ centres. Summing
\eqref{eq:target} over all inconsistent candidates and using
\eqref{eq:participation} would give $b\sum_ya_y>b\sum_Fs(F)$, although both
sums count the pairs of an inconsistent candidate and one of its centres. So
there are no inconsistent candidates, and Proposition~\ref{prop:agree}
follows.

\subsection{Large pairs}

The next lemma gives upper bounds for the numbers $g_y$ and $g_z$ at a large
pair $yz$. They come from a third point $w$ at which $y$ and $z$ both lie in
the triangle-free remainder.

\begin{lemma}\label{lem:large}
Let $q$, $b$ and $H$ be as in Proposition~\ref{prop:agree} with $b\ge1$, and
let $yz$ be a large pair in an inconsistent candidate $F$ with $s$ centres.
Let $W$ be the set of points $w\in F$ with $yzw\in H$.
\begin{enumerate}
\item If $y$ has type I with part $P$, then $z\notin P$ and
$|W\cap P|\ge k$. The pair $yw$ is small for all $w\in W\cap P$.
\item If $y$ has type II and $z\in T_y$, then $W\cap T_y$ is independent in
$G_y$, $|W\cap T_y|\ge k$, and $h_{yw}\le b-s$ for all $w\in W\cap T_y$.
\item If $y$ has type II and $z\notin T_y$, then $yw$ is small for at least
$k$ points $w\in W\cap T_y$.
\end{enumerate}
There is a point $w\in W$ for which $yw$ and $zw$ are both small. Every such
$w$ is a leaf of type II with $y,z\in T_w$, and with $u_y=u_y(F)$ and
$u_z=u_z(F)$
\begin{equation}\label{eq:largepair}
 k\le|R_{wy}|+|R_{wz}|\le u_y+u_z,\qquad
 g_y\le|R_{wz}|\le u_z,\qquad g_z\le|R_{wy}|\le u_y .
\end{equation}
\end{lemma}
\begin{proof}
Let $x$ be a centre of $F$. In (i) we have $z\notin P$, since otherwise
$h_{yz}\le u_y<k$. So $z$ has at most $b-u_y$ non-neighbours in $P$, and
$|W\cap P|\ge k$. For $w\in P$ we have $h_{yw}\le u_y<k$.

In (ii) the set $W\cap T_y$ consists of neighbours of $z$ in $T_y$, so it is
independent. If $x$ and $z$ have no common neighbour in $T_y$, all neighbours
of $z$ in $T_y$ belong to $W$, and there are at least $q-c_y\ge k$ of them.
If they have a common neighbour, then $k\le h_{yz}\le c_y\le b\le k$, so
$c_y=b=k$. By \eqref{eq:shape} all ordinary parts at $y$ then have size $q$,
and every vertex of an ordinary part is adjacent in $G_y$ to $x\in T_y$. Hence
$F\setminus\{y\}\subseteq T_y$ and $|W\cap T_y|=|W|=h_{yz}\ge k$. In both cases
a point $w\in W\cap T_y$ is non-adjacent in $G_y$ to the other points of
$W\cap T_y$ and to all centres. The centres are not in $W$, so
$h_{yw}\le q-k-s=b-s<k$.

In (iii) the point $z$ shows that $s\le b-c_y$. Since $x$ has at least
$q-c_y\ge k\ge1$ neighbours in $T_y$, we can choose $v\in A_y$. The
neighbours of $v$ in $T_y$ lie in $F$, there are at least $q-c_y$ of them, and
at most $b-c_y$ of them are not adjacent to $z$. So at least $k$ of them
belong to $W$. Such a point $w$ is not a centre, and it has the common
neighbour $v$ with $x$. Hence $h_{yw}\le c_y\le b-s<k$.

In each case $yw$ is small for at least $k$ points $w\in W$. By symmetry $zw$
is small for at least $k$ points $w\in W$. Since
$|W|\le Q-2-s<q\le2k$, some $w$ has both properties. By
\eqref{eq:small}, applied to the leaf $w$, the points $y$ and $z$ lie in the
same ordinary part at $w$ or both in $T_w$. They are adjacent in $G_w$, so $w$
has type II and $y,z\in T_w$.

There is no triangle in $G_w[T_w]$, so no point of $A_w=T_w\setminus F$ is
adjacent to both $y$ and $z$. Hence $A_w\subseteq R_{wy}\cup R_{wz}$. As
$|A_w|\ge q-c_w\ge k$, the first inequality in \eqref{eq:largepair} holds.
By \eqref{eq:outside} and \eqref{eq:small}, $|R_{wy}|\le h_{wy}\le u_y$ and
$|R_{wz}|\le h_{wz}\le u_z$. A full line $D$ through $y$ has only $y$ in
common with $F$ by Lemma~\ref{lem:meet}. It avoids $w$, and by
Lemma~\ref{lem:shape} it contains a point $v\in T_w$ adjacent to $y$ in $G_w$.
Then $v\in A_w$, and $v$ is not adjacent to $z$, so $v\in R_{wz}$. Different
lines $D$ give different points $v$, and $g_y\le|R_{wz}|$. The bound for $g_z$
follows in the same way.
\end{proof}

\subsection{The weighted inequality}

We prove \eqref{eq:target} for an inconsistent candidate $F$ with $s$ centres.

\emph{First case: $F$ contains a large pair $yz$.} We show that the leaves $y$
and $z$ alone contribute more than $bs$. We use that
$f_v\ge Q-b$ for every point $v$ if $q\ge4$, by \eqref{eq:fshape} and
$c_v\ge c_0\ge2$.

Suppose that $y$ and $z$ both have type I. By \eqref{eq:typeone} we have
$b\ge2$, so $q\ge4$. Now \eqref{eq:largepair} and \eqref{eq:typeone} give
$a_y\ge Q-b-u_z\ge Q-b-(b-s)\ge s+1$, and similarly $a_z\ge s+1$. Their
contribution is at least $(u_y+u_z)(s+1)\ge k(s+1)>bs$.

By symmetry we may now assume that $y$ has type II. Suppose that
$s\le b-c_0$. Since $c_0\ge q/3\ge2b/3$, we have $s\le b/3$, so $b\ge3$ and
$q\ge6$. If $z$ has type II, then \eqref{eq:fshape} and \eqref{eq:largepair}
give
\[
 a_y+a_z\ge2(q-1-b)+c_y+c_z-c_z-c_y\ge2(b-1).
\]
The contribution is at least
$\frac{c_0}2\cdot2(b-1)\ge\frac{2b(b-1)}3>\frac{b^2}3\ge bs$. If $z$ has type
I, put $c=c_y$. By \eqref{eq:largepair} and \eqref{eq:typeone},
$b-c\le u_z\le b-s$, and
\[
 a_y\ge q-1-b+c-u_z\ge c+s-1,\qquad a_z\ge Q-b-c\ge b+1-c>0 .
\]
The contribution is at least $\frac c2(c+s-1)+(b-c)(b+1-c)$. With $p=3c-2b$
and $r=b-3s$ we have $0\le p\le b$ and $r\ge0$, and
\[
 18\Bigl[\frac c2(c+s-1)+(b-c)(b+1-c)-bs\Bigr]
 =2b^2+bp+(4b-p)r+3p^2-9p .
\]
The right-hand side is positive, because $3p^2-9p\ge-6$ for every integer $p$
and $2b^2\ge18$. So the contribution is larger than $bs$.

Suppose finally that $y$ has type II and $s>b-c_0$. If $v$ is any leaf of type
II, then $s>b-c_v$, and by the discussion of type II
\begin{equation}\label{eq:inside}
 F\setminus\{v\}\subseteq T_v .
\end{equation}
In particular $W\subseteq T_y$ for the set $W$ of Lemma~\ref{lem:large}, and
$W$ is independent in $G_y$ by part (ii). If $z$ has type II, put $U=W$. If
$z$ has type I with part $P_z$, put $U=W\cap P_z$. By Lemma~\ref{lem:large},
$|U|\ge k$, the set $U$ is independent in $G_y$ and in $G_z$, and $yw$ and
$zw$ are small for every $w\in U$. Fix $w\in U$. Then $w$ has type II and
$y,z\in T_w$. By \eqref{eq:inside}, $|A_w|=|T_w|-q=q-c_w$. The neighbourhoods
of $y$ and $z$ in $G_w[T_w]$ are disjoint and have at least $q-c_w$ elements
each, so at least $q-c_w$ of these elements lie in $F\setminus\{w\}$. None of
them is a centre or belongs to $U$. Therefore
$(q-c_w)+(|U|-1)+s\le q$, and
\[
 b\le q-b\le|U|\le c_w+1-s\le b+1-s .
\]
It follows that $s=1$, $q=2b$ and $c_w=b$. Moreover $c_0>b-s=b-1$, that is,
$\lceil2b/3\rceil\ge b$, so $b\le2$. If $b=1$, then $q=2$ and
$|T_w|=3$, but a triangle-free graph on three vertices is bipartite. If
$b=2$, then $q=4$, and $c_v=2$ for every leaf $v$ of type II. The numbers
$h_{yw}$ and $h_{zw}$ are at most $b-s=1$ by part (ii) of
Lemma~\ref{lem:large} and by \eqref{eq:typeone}. So \eqref{eq:outside} and
\eqref{eq:largepair} give $g_y,g_z\le1$. As $f_y,f_z\ge Q-b=3$, we have
$a_y,a_z\ge2$. Both weights $\lambda_y(F)$ and $\lambda_z(F)$ are at least
$1$, and the contribution is at least $4>2=bs$.

\emph{Second case: $F$ contains no large pair.} A leaf of type I belongs to a
large pair, and so does a leaf $y$ of type II for which
$F\setminus\{y\}\not\subseteq T_y$. So every leaf $y$ has type II,
$F\setminus\{y\}\subseteq T_y$, and $|A_y|=q-c_y$. Let $yzw$ be an edge of $H$
inside $F$. The neighbourhoods of $z$ and $w$ in $G_y[T_y]$ are disjoint and
have at least $q-c_y$ elements each. At least $q-c_y$ of these elements lie in
$F\setminus\{y\}$, and none of them is a centre. Hence $s\le c_y$. A full line
through $z$ avoids $y$ and contains a neighbour of $z$ in $A_y$. The same
holds for $w$, and the points obtained in this way are all different. So
$g_z+g_w\le q-c_y$. By symmetry the same bounds hold at $z$ and at $w$. Let
$c=\min\{c_y,c_z,c_w\}$, so that $c\ge\max\{s,c_0\}$. Adding the three bounds
and using \eqref{eq:fshape}, we obtain
\begin{align*}
 a_y+a_z+a_w&\ge3(q-1-b)+(c_y+c_z+c_w)-\tfrac12\bigl(3q-c_y-c_z-c_w\bigr)\\
 &=\tfrac32q-3b-3+\tfrac32(c_y+c_z+c_w)\ \ge\ X,
 \qquad X=\tfrac32q-3b-3+\tfrac92c .
\end{align*}
The three leaves contribute at least $\frac c2X$. Since $c\ge s$, this is
larger than $bs$ if $X>2b$. From $q\ge2b$ and $c\ge q/3$ we get $X\ge3b-3$,
which is larger than $2b$ for $b>3$. If $b=2$, then $c\ge2$ and $X\ge6$. If
$b=1$, then $q\ge3$, since for $q=2$ the set $T_y$ would have three elements,
and $X\ge3$. If $b=3$, then $q\ge6$, $c\ge2$ and $X\ge6=2b$. So
\eqref{eq:target} can fail only if $b=3$ and all these inequalities are
equalities, which means $q=6$, $s=2$ and $c_y=c_z=c_w=2$.

Suppose that it fails. Every leaf lies in an edge inside $F$, so $c_y=2$ for
each of the five leaves $y$. Then $|T_y|=10$, and every vertex of $T_y$ has at
least four neighbours in $T_y$. By Lemma~\ref{lem:odd}, $T_y$ consists of five
independent pairs, arranged in a cycle, with all edges between consecutive
pairs. The set $F\setminus\{y\}$ is the closed non-neighbourhood of a centre
in $T_y$. It is the union of the pair of the centre and the two pairs that
are not next to it. The latter two are joined by four edges, and there are no
other edges. So each of the five leaves lies on exactly four edges of $H$
inside $F$, and every such edge contains three leaves. But $5\cdot4$ is not
divisible by three. This proves \eqref{eq:target} in all cases and completes
the proof of Proposition~\ref{prop:agree}.\qed

\section{The triangle-free remainder}\label{sec:remainder}

\begin{proof}[Proof of Theorem~\ref{thm:auto}]
Let $2b\le q$ and let $H$ satisfy \eqref{eq:H}. By
Proposition~\ref{prop:agree} every candidate is a full line, so $g_y=f_y$ for
every point $y$. Call a point $x$ \emph{exceptional} if the partition fixed at
$x$ in Lemma~\ref{lem:shape} is of the second kind (b). We show that there are
no exceptional points. Then all links are $Q$-partite, and
Theorem~\ref{thm:criterion} gives the embedding and its uniqueness. We shall
often use that, by Lemma~\ref{lem:shape}, the full lines through $x$ are the
sets $P\cup\{x\}$ where $P$ is an ordinary part at $x$ with $q$ elements. In
particular
\begin{equation}\label{eq:noline}
 \text{no full line contains an exceptional point $x$ and a point of $T_x$.}
\end{equation}

\emph{Small orders.} For $b=0$ there are no exceptional points, because
$1\le c_0\le c_x\le b$ is impossible. For $q=2$ and $b=1$ the set $T_x$ would
have three elements, but a triangle-free graph on three vertices is bipartite.
Let $q=3$ and $b=1$. At an exceptional point $x$ we have $c_x=1$, the graph
$G_x[T_x]$ is a five-cycle, and both ordinary parts have size three, so
$g_x=2$. At every other point three of the four parts have size three, so
$g_x=3$. Let $x$ be exceptional and $y\in T_x$. By \eqref{eq:noline} the full
lines through $y$ avoid $x$. So each of them contains one of the two
neighbours of $y$ in $T_x$, and different lines contain different neighbours.
Hence $g_y\le2$, and $y$ is exceptional. If there is an exceptional point,
there are thus $e\ge6$ of them among the $12$ points. Let $m$ be the number of
full lines. Counting incidences, and then ordered pairs of full lines by their
common point, we get
\[
 4m=2e+3(12-e)=36-e,\qquad m(m-1)=2e+6(12-e)=72-4e .
\]
Eliminating $m$ gives $e(e-4)=0$, a contradiction.

\emph{The pairs cut out by full lines.} Let $q\ge4$, and put $g=Q-b$. Then
$2g\ge q+2$, and $g_y\ge g$ for all $y$ by \eqref{eq:fshape}, since
$c_y\ge c_0\ge2$ at exceptional points. Suppose that $x$ is exceptional. Put
$T=T_x$, $t=|T|$ and $J=G_x[T]$. Every full line that avoids $x$ contains
exactly two points of $T$. Let $J'$ be the graph on $T$ whose edges are these
pairs. Different lines give different edges, and $J'$ is a subgraph of $J$.
By \eqref{eq:noline} the degree of $y\in T$ in $J'$ is $g_y$. Moreover
$t\le2q-c_0<4g$.

Let $y\in T$. Suppose first that $x$ lies in an ordinary part $P$ at $y$, and
put $A=(P\cup\{y\})\setminus\{x\}$. Since no full line contains $x$ and $y$,
we have $|A|=|P|\le q-1$. We claim that every full line $D$ that avoids $x$
meets $A$ in exactly one point. If $y\notin D$, then $D$ has exactly one point
in $P$, and this point is not $x$. If $y\in D$, suppose that $D$ contains a
point $w\in P\setminus\{x\}$. Then $xyw\notin H$, so $x\in C_{yw}=D$, a
contradiction. This proves the claim. Let $a=|A\setminus T|$.
\begin{itemize}
\item If $a=0$, then every edge of $J'$ has exactly one end in $A$, and $J'$
is bipartite with parts $A$ and $T\setminus A$.
\item If $a>0$, choose $u\in A\setminus T$. We have $xyu\notin H$, so a full
line through $x$ and $u$ would also contain $y$, which \eqref{eq:noline}
excludes. Hence the full lines through $u$ avoid $x$. Each of them meets $A$
only in $u$, and so they give a matching of at least $g$ edges of $J'$ inside
$T\setminus A$. At a vertex of $T\setminus A$, the edges of $J'$ inside
$T\setminus A$ come from lines that meet $A$ in different points of
$A\setminus T$, so there are at most $a$ of them. Both ends of an edge of the
matching therefore have at least $g-a$ neighbours in $A\cap T$, and these are
different for the two ends because $J$ has no triangle. As the matching covers
at least $2g$ vertices of $T\setminus A$,
\[
 2(g-a)\le|A\cap T|\le t-2g .
\]
In $G_x$ the vertex $y$ is not adjacent to the $a$ points of $A\setminus T$.
So at most $q-a$ vertices of $T$ lie in its closed non-neighbourhood, and
\begin{equation}\label{eq:bigdegree}
 \deg_J(y)\ge t-q+a\ge\frac t2+2g-q>\frac t2 .
\end{equation}
\end{itemize}
Suppose next that $x\in T_y$. Then $y$ is exceptional, and by
\eqref{eq:fshape}
\begin{equation}\label{eq:smalldegree}
 \deg_J(y)\ge\deg_{J'}(y)=g_y\ge\mu,\qquad \mu=q-1-b+c_0 .
\end{equation}

\emph{$J'$ is not bipartite.} Suppose that it is. All degrees of $J'$ are at
least $g$, so every component has at least $2g$ vertices. Since $t<4g$, $J'$
is connected. As $J$ is not bipartite, it has an edge inside one of the two
sides of $J'$. The neighbourhoods of its ends in $J'$ are disjoint, so the
other side $Z$ has at least $2g$ vertices. There is no edge of $J$ inside $Z$,
since otherwise the first side would also have at least $2g$ vertices. Let
$y\in Z$. Then $\deg_J(y)\le t-2g<t/2$. Moreover
\[
 \mu-(t-2g)\ge(q-1-b+c_0)-(2q-c_0)+2(Q-b)=q+1-3b+2c_0>0,
\]
because $q\ge2b$ and $c_0\ge2b/3$. So neither \eqref{eq:bigdegree} nor
\eqref{eq:smalldegree} holds. Hence $x$ lies in an ordinary part at $y$ and
$a=0$. Since $J'$ is connected, $A$ is one of its sides, and $y\in A\cap Z$
gives $A=Z$. But $|A|\le q-1<2g\le|Z|$, a contradiction.

\emph{The parameters that remain.} So $J'$ is not bipartite, $a=0$ is
impossible, and for every $y\in T$ one of \eqref{eq:bigdegree} and
\eqref{eq:smalldegree} holds. By Lemma~\ref{lem:odd} some vertex of $J$ has
degree at most $2t/5<t/2$, so $\mu\le2t/5$. On the other hand $t\le2q-c_0$
gives
\[
 5\mu-2t\ge q+7c_0-5-5b .
\]
The right-hand side is at least $\frac56q-5$, which is positive for $q>6$.
For $q=4$ and $q=5$ we have $c_0=2$ and $b\le2$, and the value is at least
$3$. For $q=6$ and $b\le2$ it is at least $5$. For $q=6$ and $b=3$ it is
zero. Hence $q=6$, $b=3$, $\mu=4$ and $t=10$, and $J$ has minimum degree
$4=2t/5$. By Lemma~\ref{lem:odd}, $J$ arises from a five-cycle by replacing
every vertex by two independent vertices. It is regular of degree four, so
\eqref{eq:bigdegree} holds for no $y\in T$. Thus $x\in T_y$ for every
$y\in T_x$, and \eqref{eq:smalldegree} gives $J'=J$. All this is true for
every exceptional point $x$.

\emph{The case $q=6$, $b=3$.} Let $\Gamma$ be the graph on the exceptional
points in which $x$ and $y$ are adjacent if $y\in T_x$. We have just seen that
this relation is symmetric. Let $y,z$ be distinct points of $T_x$. If $yz$ is
an edge of $J=J'$, some full line contains $y$ and $z$, so $z\notin T_y$ by
\eqref{eq:noline}. If $yz$ is not an edge of $J$, then $z$ is a non-neighbour
of $x$ in $G_y$. Since $x$ has degree four in $G_y[T_y]$, its closed
non-neighbourhood has six elements in $T_y$ and, as $q=6$, no others. Hence
$z\in T_y$. So the neighbours of $x$ in $\Gamma$ induce the complement of $J$.
This complement consists of five pairs of adjacent vertices, arranged in a
cycle, with all edges between consecutive pairs.

Let $xy$ be an edge of $\Gamma$ and let $y'$ be the other element of the pair
of $y$ in the neighbourhood of $x$. The common neighbours of $x$ and $y$ are
$y'$ and the four points of the two pairs next to $\{y,y'\}$. Here $y'$ is
adjacent to the other four, and there is no edge between the two pairs. Thus
$y'$ is the only common neighbour of $x$ and $y$ that is adjacent to all other
common neighbours. This description is symmetric in $x$ and $y$, so each edge
$xy$ of $\Gamma$ determines a triangle $xyy'$. In the neighbourhood of $x$ the
pair of $y'$ is also $\{y,y'\}$, so the edge $xy'$ determines the same
triangle. Exchanging $x$ and $y$, we see that the same holds for $yy'$. So the
edges of $\Gamma$ are partitioned into these triangles.

Now let $K$ consist of $x$ and two consecutive pairs in its neighbourhood.
The five points of $K$ are pairwise adjacent in $\Gamma$. Let $uv$ be an edge
inside $K$. As we have seen, the common neighbours of $u$ and $v$ are the third
point of the triangle determined by $uv$ and the points of two pairs that are
not joined to each other. So any three pairwise adjacent common neighbours of
$u$ and $v$ include this third point. The other three points of $K$ are such
common neighbours, and therefore the triangle determined by $uv$ lies in $K$.
Hence the ten edges inside $K$ are partitioned into triangles, which is
impossible. This proves that there are no exceptional points.

\emph{The maximum codegree.} Let $\Pi$ be a projective plane of order $q$,
delete $b$ points, and let $H$ consist of all noncollinear triples of the
remaining points. By Theorem~\ref{thm:omit} it is nonempty and
$\delta_2^+(H)\ge q^2-b$. Its links are $Q$-partite and contain no $K_{Q+1}$.
By Lemma~\ref{lem:pairs} no nonempty $3$-graph on $N-b$ points whose links
contain no $K_{Q+1}$ has a minimum positive codegree larger than $q^2-b$. So
the maximum is $q^2-b$. Conversely, if the maximum is $q^2-b$, then a
$3$-graph that attains it satisfies \eqref{eq:H}, and it embeds in a
projective plane of order $q$ by what we have proved.
\end{proof}

\section{Two examples}\label{sec:examples}

The first example shows that the links need not be $Q$-partite under
\eqref{eq:H}, and the second that Theorem~\ref{thm:criterion} fails for
$b=q$. In the first example we write $A$ for the point $10$ and list the
triples that are not edges.

\begin{example}[An obstruction on eleven points]\label{ex:eleven}
Let $(q,b)=(3,2)$, and take all triples on $0,1,\ldots,9,A$ except the
following $35$.
\begin{center}
\begin{tabular}{l}
\texttt{012 013 023 045 048 056 067 078 09A}\\
\texttt{123 157 15A 168 169 17A 189}\\
\texttt{247 249 258 259 267 26A 28A}\\
\texttt{346 34A 356 359 378 379 38A}\\
\texttt{458 46A 479 57A 689}
\end{tabular}
\end{center}
The remaining $130$ triples form a $3$-graph that satisfies \eqref{eq:H} and
has no embedding in a projective plane of order $3$. Its links at the points
$1$ and $4$ are $4$-partite, and the other nine links are not.
\end{example}
\begin{proof}
Deleting $x$ from the displayed triples containing it gives these
components of the complement of $G_x$. A string of length at least three
denotes a cycle in the indicated order, a pair an edge and a single symbol
an isolated vertex.
\begin{center}
\begin{tabular}{clcl}
\toprule
$x$&Components&$x$&Components\\ \midrule
0&\texttt{123 45678 9A}&1&\texttt{023 4 57A 689}\\
2&\texttt{013 476A859}&3&\texttt{012 465978A}\\
4&\texttt{058 1 279 36A}&5&\texttt{0482936 17A}\\
6&\texttt{0534A27 189}&7&\texttt{0624938 15A}\\
8&\texttt{0452A37 169}&9&\texttt{0A 168 24735}\\
$A$&\texttt{09 157 26438}&&\\ \bottomrule
\end{tabular}
\end{center}
In each row all degrees are at most two, and the independence numbers of the
components, which are $\lfloor j/2\rfloor$ for a cycle of length $j$ and $1$
for an edge or a point, add up to four. So no link contains $K_5$, and every
pair of points lies in at least $9-2=7$ edges. A link is $4$-partite exactly
when the vertices of its complement can be covered by four cliques. A
triangle, an edge and a point can each be covered by one clique, and a cycle
of length $j\ge5$ needs $\lceil j/2\rceil$ of them. The rows of $1$ and $4$
give four cliques, and every other row gives five. By
Theorem~\ref{thm:criterion} there is no embedding.
\end{proof}

In the second example all links are $Q$-partite, and only the number of
missing points is too large. To \emph{double} a point $p$ of a $3$-graph means
to add a new point $p'$ and all triples $p'yz$ for which $pyz$ is an edge.
Then no edge contains both $p$ and $p'$, and the codegrees of the pairs $p'y$
are those of the pairs $py$. In the link of any other point, $p'$ has the same
neighbours as $p$ and is not adjacent to $p$. The links of $p$ and $p'$ are
obtained from the old link of $p$ by adding an isolated vertex. So doubling
does not decrease the minimum positive codegree, and links that are
$Q$-partite or contain no $K_{Q+1}$ keep this property.

\begin{example}[Doubling a point, $b=q$]\label{ex:clone}
Let $V_0$ be the point set of an affine plane of order $q$, and let $H$ arise
from the $3$-graph of all noncollinear triples of $V_0$ by doubling a point
$p$. Then $H$ has $q^2+1=N-q$ points, its links are $Q$-partite, and
$\delta_2^+(H)=q^2-q$, but $H$ has no embedding in a projective plane of order
$q$.
\end{example}
\begin{proof}
Any two points of $V_0$ lie in exactly $q^2-q$ noncollinear triples of $V_0$,
and the lines through a point of $V_0$ divide its link into $Q$ independent
sets. After the doubling the links are still $Q$-partite. All positive
codegrees are at least $q^2-q$, and the pairs $py$ still have codegree
$q^2-q$.

Suppose that $H$ is embedded in a projective plane $\Pi$ of order $q$. Let $B$
be the set of the $Q$ points of $\Pi$ outside $V_0$, so that $p'\in B$. Points
of $V_0$ that are collinear in $\Pi$ are collinear in the affine plane. Hence
no line of $\Pi$ has $Q$ points in $V_0$, and every line $L$ of $\Pi$ contains
$i_L\ge1$ points of $B$. Counting incidences and ordered pairs of points of
$B$, we get
\[
 \sum_L(i_L-1)=Q^2-N=q,\qquad \sum_Li_L(i_L-1)=qQ .
\]
Hence $\sum_L(i_L-1)(Q-i_L)=0$. Since $1\le i_L\le Q$ for every line, all terms
vanish, and every line with $i_L>1$ has $i_L=Q$. So $B$ is a line, and every
other line of $\Pi$ has $q$ points in $V_0$. These points form a line of the
affine plane. (For $q=2$ any two points do.) Now $q$ lines through $p'$ are
different from $B$, and only one of them contains $p$. Let $y,z\in V_0$ be two
points on another one. Then $p$, $y$, $z$ are not collinear in the affine
plane, so $p'yz\in H$, although $p'$, $y$, $z$ are collinear in $\Pi$.
\end{proof}

\section{Questions}\label{sec:questions}

\subsection{More than half of the order}

By Theorems~\ref{thm:criterion} and~\ref{thm:auto} the links are automatically
$Q$-partite if $2b\le q$. By Example~\ref{ex:eleven} this is false for
$(q,b)=(3,2)$.

\begin{question}\label{q:range}
For which pairs $(q,b)$ with $q/2<b<q$ does \eqref{eq:H} imply that every
link of $H$ is $Q$-partite, so that $H$ embeds in a projective plane of order
$q$? In particular, are there infinitely many $q$ for which this fails for
some $b<q$?
\end{question}

The pair $(3,2)$ is the only one for which we know that it fails. Since
Theorem~\ref{thm:auto} covers all pairs with $q=2$, and the pairs with
$q=3$ are settled by it and by the example, the first pair in question is
$(4,3)$. It concerns $3$-graphs on $18$ points in which no link contains
$K_6$ and every positive codegree is at least $13$. For the pair $(12,7)$ a
positive answer is stated in \cite[Theorem~22.16]{report}, see
Section~\ref{subsec:earlier}. Apart from $(3,2)$ and $(12,7)$ we know of no pair
with $q/2<b<q$ for which the question has been answered.

The condition $2b\le q$ enters through Lemma~\ref{lem:decomp}, which needs
$q^2+q-b\ge(2Q-1)q/2$ vertices in a link. Just below this bound a single link
can have a different form. For $(q,b)=(3,2)$ a link has ten vertices, minimum
degree at least seven and no $K_5$. All this is true for the join of two
five-cycles. But this graph is not the union of two independent sets and a
triangle-free graph. An independent set of the join lies in one of the two
cycles. If one is removed from each cycle, an edge remains in both and there
is a $K_4$. If both are removed from the same cycle, a vertex of it remains,
and this vertex forms a triangle with an edge of the other cycle. So for
larger $b$ the links would have to be compared with each other before they are
decomposed. The counting in Section~\ref{sec:agree} also uses $2b\le q$. In
Lemma~\ref{lem:large} two sets of at least $q-b$ points are chosen among the
$q-1$ other points of a candidate, and they must have a common element. A
different argument is needed there as well.

\subsection{Smaller codegrees}

The number $q^2-b$ in Theorem~\ref{thm:criterion} cannot be replaced by
$q^2-b-1$. To see this, delete $b+1$ points from a projective plane of order
$q$, take the $3$-graph of all noncollinear triples of the remaining points,
and double one of these points, $p$, as in Section~\ref{sec:examples}. The new
$3$-graph has $N-b$ points, $Q$-partite links and positive codegrees of at
least $q^2-b-1$. Since $b+1<Q$, some line $\ell$ through $p$ has lost no
point. If a remaining point $x$ lies on a line whose other $q$ points have all
been deleted, then these are all the deleted points, and $x$ is the only
remaining point on their line. So there is at most one such point, and we can
choose $x\in\ell\setminus\{p\}$ such that every line through $x$ contains
another remaining point. Two points are adjacent in the link of $x$ exactly
when they lie on different lines through $x$, where the new point $p'$ is
counted as a point of $\ell$. So this link has only one partition into $Q$
independent sets. One of them consists of $p'$ and the $q$ points of $\ell$
other than $x$. But in an embedding the lines through $x$ would give a
partition into $Q$ independent sets with at most $q$ elements each.

This $3$-graph still has a map to the plane that sends all edges to
noncollinear triples, but the map sends $p$ and $p'$ to the same point. We ask
whether this is the only new phenomenon when the codegrees drop by one.

\begin{question}\label{q:lower}
Is the following true for all sufficiently large $q$? Let $H$ be a nonempty
$3$-graph on $q^2+q+1$ points such that no link contains $K_{q+2}$ and
$\delta_2^+(H)\ge q^2-1$. Then there are a projective plane $\Pi$ of order
$q$ and a map from the points of $H$ to the points of $\Pi$, not necessarily
injective, that sends every edge of $H$ to a noncollinear triple.
\end{question}

For $\delta_2^+(H)\ge q^2$ the answer is positive for every $q$, by
Theorem~\ref{thm:auto} with $b=0$ or by Teschke's theorem. For
$\delta_2^+(H)\ge q^2-1$ and $q=3$ the answer is negative. In
Example~\ref{ex:eleven} the points $1$ and $4$ lie in nine common edges, every
other pair that contains $1$ or $4$ lies in seven edges, and there is no pair
$x,y$ for which both $xy1$ and $xy4$ are absent. Therefore, if each of the
points $1$ and $4$ is doubled, all positive codegrees of the resulting
$3$-graph on $13$ points are at least $8$. Its links contain no $K_5$. Every
other point lies in an edge with the point $0$, so a map as in the question
would divide the link of $0$ into four independent sets, one for each line
through the image of $0$. But this link contains the link of $0$ in
Example~\ref{ex:eleven}, which is not $4$-partite.

If there is a projective plane of order $q$, a result of Teschke
\cite[Corollary~3]{teschke} bounds the number of triples in which such an $H$
differs from a balanced blow-up of the $3$-graph of noncollinear triples of a
plane. The bound contains a constant that depends on $q$ in an unspecified way,
and it does not decide the question. Our method stops because an independent set
of size $q$ in a link need not be complete to the remaining vertices when the
codegrees are allowed to be $q^2-1$. Then two sets of $Q$ points without an edge
can have many common points. In the first example of this subsection, $\ell$ and
$(\ell\setminus\{p\})\cup\{p'\}$ are two such sets. So Lemma~\ref{lem:meet}, on
which all our counts depend, is no longer available.

\subsection{Orders without a plane}

If there is no projective plane of order $q$ and $2b\le q$, then
Theorem~\ref{thm:auto} shows that $\delta_2^+(H)\le q^2-b-1$ for every
nonempty $3$-graph $H$ on $N-b$ points whose links contain no $K_{Q+1}$. If, in
addition, $q-1$ is a prime power, then the maximum of $\delta_2^+(H)$ over
these $3$-graphs is $q^2-b-2$ or $q^2-b-1$. For the lower bound, take $q-3$
lines of the Desarguesian plane of order $q-1$, no three of them through a
common point. (A dual conic consists of $q$ such lines.) Replace every point
of the plane by $2-i$ copies, where $i\in\{0,1,2\}$ is the number of chosen
lines through it. The plane has $q^2-q+1$ points and $q$ points on every line,
so there are $2(q^2-q+1)-q(q-3)=q^2+q+2$ copies. Each chosen line contains
$q-4$ points without a copy and four points with one copy. On every other line
there are $2q-(q-3)=q+3$ copies. Let the edges be all triples of copies of
three noncollinear points. Then the links are $q$-partite. If any $b+1$ of the
copies are deleted, $N-b$ of them remain, and every positive codegree is at
least $(N-b)-(q+3)=q^2-b-2$. In general we do not know how far the bound
$q^2-b-1$ is from the truth.

\begin{question}\label{q:six}
What is the largest value of $\delta_2^+(H)$ for a nonempty $3$-graph $H$ on
$43$ points in which no link contains $K_8$?
\end{question}

This is the case $q=6$, $b=0$, and the maximum is $34$ or $35$. For the lower
bound, the construction above uses three lines of the plane of order $5$ that
do not pass through a common point. The three points in which two of them meet
are omitted, the other twelve points on these lines are kept, and the
remaining sixteen points are doubled. This gives $44$ points. Every line other
than the three chosen ones contains nine of them, namely $1+4\cdot2$ if it
passes through an omitted point and $3+3\cdot2$ if it does not. So every
positive codegree is at least $44-9=35$, and it is at least $34$ after one
point has been deleted. The upper bound $35$ already follows from Teschke's
theorem. Since there is no projective plane of order $6$, the maximum is $34$
exactly when the statement in Question~\ref{q:lower} holds for $q=6$. A
$3$-graph on $43$ points with $\delta_2^+(H)=35$ would have a link that
contains $K_7$, because Luo's bound for links without $K_7$ gives
$\delta_2^+(H)\le25\cdot43/31<35$. The method of this paper excludes only the
value $36$. It starts from equality in Lemma~\ref{lem:pairs} and gives no
information on $3$-graphs with $\delta_2^+(H)=35$. For the same $q$ and a
large number $n$ of points, Luo \cite[Question~1]{luo} asks for the limit of
the largest value of $\delta_2^+(H)/n$. Teschke \cite[Theorem~C]{teschke}
proved that this limit is smaller than $36/43$.

\paragraph{Research and writing.}
Yeongjun Kim directed the research. ChatGPT and Codex (OpenAI) contributed
to the mathematical arguments, computations and drafting. Claude Code
(Anthropic) contributed to writing, checking proofs and revising the text.
These checks were internal.


\begin{thebibliography}{99}

\bibitem{aes}
B. Andr\'asfai, P. Erd\H{o}s and V. T. S\'os,
\emph{On the connection between chromatic number, maximal clique and minimal
degree of a graph},
\href{https://doi.org/10.1016/0012-365X(74)90133-2}{Discrete Math. \textbf{8}
(1974), no.~3, 205--218}.

\bibitem{bhlp}
J. Balogh, A. Halfpap, B. Lidick\'y and C. Palmer,
\emph{Positive co-degree densities and jumps},
\href{https://doi.org/10.5802/igt.16}{Innov. Graph Theory \textbf{3} (2026),
1--36}.

\bibitem{br}
R. H. Bruck and H. J. Ryser,
\emph{The nonexistence of certain finite projective planes},
\href{https://doi.org/10.4153/CJM-1949-009-2}{Canad. J. Math. \textbf{1}
(1949), 88--93}.

\bibitem{dow}
S. Dow,
\emph{An improved bound for extending partial projective planes},
\href{https://doi.org/10.1016/0012-365X(83)90036-5}{Discrete Math. \textbf{45}
(1983), 199--207}.

\bibitem{gl}
W. Goddard and J. Lyle,
\emph{Dense graphs with small clique number},
\href{https://doi.org/10.1002/jgt.20505}{J. Graph Theory \textbf{66} (2011),
no.~4, 319--331}.

\bibitem{hlp}
A. Halfpap, N. Lemons and C. Palmer,
\emph{Positive co-degree density of hypergraphs},
\href{https://doi.org/10.1002/jgt.23260}{J. Graph Theory \textbf{110} (2025),
no.~2, 209--222}.

\bibitem{hhlzz}
J. Hou, X. Hou, X. Liu, J. Zeng and Y. Zhang,
\emph{A note on the $t$-partite link problem of F\"uredi}, preprint,
\href{https://arxiv.org/abs/2605.11049v1}{arXiv:2605.11049v1} (2026).

\bibitem{report}
Y. Kim,
\emph{Completion, stability, and supersaturation in the Zarankiewicz problem and
finite projective planes},
\href{https://github.com/yeongjun-math/zarankiewicz-grid/blob/5968c82e3f42aa51f4b2973261b4829a3718b91d/results/grid-research-report-v2.pdf}{research
report, version 2.0.0} (2026).

\bibitem{lts}
C. W. H. Lam, L. Thiel and S. Swiercz,
\emph{The non-existence of finite projective planes of order $10$},
\href{https://doi.org/10.4153/CJM-1989-049-4}{Canad. J. Math. \textbf{41}
(1989), no.~6, 1117--1123}.

\bibitem{luo}
H. Luo,
\emph{Positive codegree density of suspensions of graphs}, preprint,
\href{https://arxiv.org/abs/2611.13380v2}{arXiv:2611.13380v2} (2026).

\bibitem{stinson}
D. R. Stinson,
\emph{A short proof of a theorem of de Witte},
Ars Combin. \textbf{14} (1982), 79--86.

\bibitem{sun}
Z. Sun,
\emph{Four-cycle supersaturation and polarity stability at $q^2+q$ vertices},
preprint,
\href{https://hexagonmath.org/2611.00176v2}{Hexagon 2611.00176v2} (2026).

\bibitem{teschke}
M. Teschke,
\emph{Projective planes, partite links and generalized daisies}, preprint,
\href{https://hexagonmath.org/2612.09058v3}{Hexagon 2612.09058v3} (2026).

\end{thebibliography}
\end{document}